\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\kl}{\operatorname{kl}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Lap}{\operatorname{Lap}}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\logit}{\operatorname{logit}}
\newcommand{\Alt}{\mathcal{A}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\begin{document}

\title[Conditional and unconditional error for Bernoulli AO-Pri-BAI]{Conditional and unconditional error for Bernoulli AO-Pri-BAI}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{abstract}
For Bernoulli AO-Pri-BAI with exact sampling, fix $K\ge2$ arms with means $\mu\in(0,1)^K$, unique best arm $i$ and privacy budget $\varepsilon>0$. The last pull completes a fresh Laplace tree node of scale $b=(1+\lceil\log_2 T\rceil)/\varepsilon$. This forces the frequentist error $p_T$ to satisfy $-T^{-1}\log p_T\to0$. Yet for exploration $t^{-\alpha}$ with $0<\alpha<1$ and deterministic inverse temperatures $\beta_t>0$ tending to infinity, the error conditional on the terminal history has almost-sure exponent equal to the positive game value of Chen, Bian, Wu and Tan. With deterministic terminal counts of limiting proportions $w$, the tree gives $-(b/T)\log p_T\to\min_{j\ne i}(\mu_i-\mu_j)\min(w_i,w_j)$. Under adaptive sampling this slower exponent vanishes for $\beta_t\asymp t^\rho$, $\rho>1/2$, or for repeated suboptimal means with $\beta_t\ge c t^\rho$, $c,\rho>0$. One terminal Laplace release attains the fixed interior design exponent. No private policy attains its optimized value everywhere.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Conditional versus frequentist error in private fixed-budget identification}\label{subsec:problem}
A fixed-budget policy makes $T\ge1$ sequential pulls of $K\ge2$ independent Bernoulli arms, then recommends $\hat{a}_T\in[K]=\{1,\ldots,K\}$. The unknown $\mu\in(0,1)^K$ has unique best arm $i$. We require pure $\eps$-differential privacy ($\eps>0$) of the action and recommendation transcript under changing one cell of the local-pull reward table. Logarithms are natural except $\log_2$.

Chen, Bian, Wu, and Tan~\cite[Algorithm~1 and Appendix~E]{ChenBianWuTan2026} introduced the adaptive policy AO-Pri-BAI. It maintains arm-wise binary Laplace trees, updates its sampling design via AdaHedge against Gibbs challengers, and mixes in uniform exploration with weight $t^{-\alpha}$. Once all pulls are complete, the counts $N_T$ and private estimates $m^T$ determine a product Gibbs law $q_{\mathrm{Final}}$. The policy recommends the largest coordinate of a fresh draw.

\pagebreak
We study two error probabilities for this rule.
\begin{equation}\label{eq:two-errors}
\begin{aligned}
  R_T &\coloneqq \PP_\mu\bigl(\hat{a}_T \ne i \;\big|\; \mathcal{H}_T\bigr)
  = q_{\mathrm{Final}}\bigl(\{\theta\in(0,1)^K : \arg\max_{a\in[K]}\theta_a \ne i\}\bigr),\\
  p_T(\mu) &\coloneqq \PP_\mu(\hat{a}_T \ne i) = \E_\mu[R_T],
\end{aligned}
\end{equation}
Here $\mathcal{H}_T$ is the history just before the fresh terminal draw (Definition~\ref{def:forest}). Its conditional error depends only on $(N_T,m^T)$, so conditioning just on those two statistics gives the same $R_T$ by the tower property. Chen, Bian, Wu, and Tan explicitly distinguish the two errors after~\cite[Theorem~6.1]{ChenBianWuTan2026}. Their Theorem~4.1 bounds the frequentist exponent for consistent $\eps$-private policies whose pull fractions converge \emph{almost surely} to a common design on every instance. Their Appendix~D uses expected allocations in the finite-horizon comparison. Their Theorem~6.1 proves $\liminf_{T\to\infty}-T^{-1}\log R_T\ge\tau(\mu)$ almost surely for $0<\alpha<1/2$. This does not determine the exponent of $\E_\mu[R_T]$. Even summable exceptional probabilities can dominate that expectation.

To state the benchmark precisely, write $\kl(u,y)=u\log(u/y)+(1-u)\log((1-u)/(1-y))$ for Bernoulli relative entropy ($u\in[0,1]$, $y\in(0,1)$, with $0\log 0=0$) and define the one-dimensional privacy-aware divergence of~\cite[Section~4]{ChenBianWuTan2026}, in the stated argument order (proposed alternative coordinate first, reference mean second), by
\begin{equation}\label{eq:d-def}
  d(x,y) \coloneqq \inf_{u\in(0,1)} \bigl\{\eps\abs{x-u} + \kl(u,y)\bigr\},
  \qquad x\in[0,1],\quad y\in(0,1).
\end{equation}
Let $\Delta_K=\{w\in[0,1]^K : \sum_{a=1}^K w_a = 1\}$ denote the probability simplex. We use $\operatorname{int}(\Delta_K)$ for its relative interior, where all coordinates are positive. For $w\in\Delta_K$, $m\in(0,1)^K$, and a candidate leader $k\in[K]$, define the additive objective $F(w,m,z)\coloneqq\sum_{a=1}^K w_a d(z_a,m_a)$ for $z\in[0,1]^K$, the pairwise empirical game payoff
\begin{equation}\label{eq:J-def}
  J_k(w,m) \coloneqq \min_{j\ne k}\ \min_{0\le x\le y\le 1}
  \bigl\{w_k d(x,m_k) + w_j d(y,m_j)\bigr\},
\end{equation}
and the instance-optimal static game value
\begin{equation}\label{eq:tau-def}
  \tau(\mu) \coloneqq \max_{w\in\Delta_K} J_i(w,\mu).
\end{equation}
Setting $z_a=m_a$ for $a\notin\{k,j\}$ and using continuity on $(0,1)^K$ identifies $J_k(w,m)$ with the infimum of $F(w,m,z)$ over the open alternative region $\Alt_k\coloneqq\{z\in(0,1)^K : \max_{j\ne k} z_j > z_k\}$ (and likewise over alternatives admitting a unique wrong leader); thus $\tau(\mu)>0$ coincides with the optimal exponent $\tau^*(\mu)$ of~\cite[Section~4]{ChenBianWuTan2026}.

\subsection{Summary of main results}\label{subsec:main-results}
Throughout the adaptive analysis we fix $K\ge 2$, $\mu\in(0,1)^K$ with unique best arm $i$, privacy budget $\eps>0$, exploration parameter $\alpha\in(0,1)$, and deterministic inverse temperatures $\beta_t>0$ with $\beta_t\to\infty$, and we analyze the exact sampling rule of~\cite[Algorithm~1 and Appendix~E]{ChenBianWuTan2026}, allowing the wider exploration range above. Each arm maintains a complete binary tree of height
\begin{equation}\label{eq:tree-scale}
  h = h_T \coloneqq 1 + \lceil \log_2 T \rceil,
  \qquad
  b = b_T \coloneqq \frac{h_T}{\eps},
\end{equation}
with independent $\Lap(b)$ node noises, smoothed clipped dyadic-prefix mean estimates $m_a(n)$ (Definition~\ref{def:forest}), independent exact challenger and action draws at each round (Definition~\ref{def:aopri}), and an exact terminal draw from $q_{\mathrm{Final}}$ with Lebesgue density proportional to $\exp(-T F(N_T/T,m^T,z))$ on $(0,1)^K$. No claim in this paper applies automatically to a finite-step Markov chain Monte Carlo approximation of the challenger or terminal Gibbs distributions.

Our first theorem applies to every completed-node causal sampling rule with the same tree estimates and fresh Gibbs recommendation, including \textnormal{AO-Pri-BAI}.

\begin{theorem}[Fresh final-node noise and zero speed-$T$ unconditional exponent]\label{thm:fresh-node}
Fix $K\ge 2$, $\eps>0$, and $\mu\in(0,1)^K$ with unique best arm $i$. Consider any causal horizon-$T$ sampling rule ($T\ge 1$) that never inspects the noise of an incomplete dyadic tree node, forms terminal estimates $m^T$ by the smoothed clipped prefix rule~\eqref{eq:est}, and recommends the largest coordinate of an independent draw from $q_{\mathrm{Final}}$. Put $B_T \coloneqq b_T\log(8KT)$. Then for every integer $T\ge 1$,
\begin{equation}\label{eq:fresh-floor}
  p_T(\mu) \ge \frac{e^{-2\eps}}{8 T^2}
  \exp\left(-\frac{T + h_T B_T}{b_T}\right).
\end{equation}
Since $b_T=(1+\lceil\log_2 T\rceil)/\eps\to\infty$ and $h_T B_T / b_T = O((\log T)^2)$, it follows that
\[
  \lim_{T\to\infty} -\frac{1}{T}\log p_T(\mu) = 0.
\]
\end{theorem}

The mechanism behind Theorem~\ref{thm:fresh-node} is structural: if the final pull $A_T=a$ brings arm $a$ to local count $n\ge 1$, the rightmost maximal dyadic interval $I(n)=[n-2^{v_2(n)}+1,n]$ covering $[1,n]$ is completed for the first time at round $T$ (incorporating binary carries when $n$ is even, where the single leaf $[n,n]$ is absent from the cover). Conditional on the pre-revelation history $\mathcal{H}_T^-$ through $A_T$ and its raw reward, the noise $\zeta_{a,I(n)}$ still has exact law $\Lap(b_T)$, and a single adverse tail excursion of magnitude $T+h_T B_T$ drives $m_a^T$ to the boundary $1/(n+2)$ (if $a=i$) or $1-1/(n+2)$ (if $a\ne i$) at negative logarithmic probability cost $O(T/\log T)=o(T)$.

Our second theorem establishes the exact almost-sure conditional exponent across the extended exploration range $0<\alpha<1$ while bracketing $-\log p_T(\mu)$ between polynomial-logarithmic scales.

\begin{theorem}[Conditional limit versus unconditional window for exact \textnormal{AO-Pri-BAI}]\label{thm:cond-limit}
Fix $K\ge 2$, $\eps>0$, $\alpha\in(0,1)$, deterministic $\beta_t>0$ with $\beta_t\to\infty$ as $t\to\infty$, and $\mu\in(0,1)^K$ with unique best arm $i$. Under the exact \textnormal{AO-Pri-BAI} procedure of Definition~\ref{def:aopri}, for every joint probability space coupling the horizon-$T$ runs with their prescribed marginal laws,
\begin{equation}\label{eq:cond-vs-uncond}
  -\frac{1}{T}\log R_T \longrightarrow \tau(\mu) > 0 \quad\text{almost surely},
  \qquad
  -\frac{1}{T}\log p_T(\mu) \longrightarrow 0.
\end{equation}
Moreover, there exist constants $0<c\le C<\infty$, depending on $K,\eps,\alpha,\mu$ and $(\beta_t)_{t\ge 1}$, such that for all sufficiently large $T$,
\begin{equation}\label{eq:rate-window}
  \frac{c\, T^{1-\alpha}}{\log T}
  \le -\log p_T(\mu)
  \le \frac{C\, T}{\log T}.
\end{equation}
\end{theorem}

Theorem~\ref{thm:fresh-node} shows that for this tree and Gibbs recommendation the fastest possible exponential scale for $p_T(\mu)$ is $T/b_T \asymp T/\log T$. When the terminal pull counts are deterministic, $p_T(\mu)$ has a sharp exponent, positive for interior limiting designs, on this slower scale governed by raw mean gaps rather than by the nonlinear divergence $d$.

\begin{proposition}[Deterministic terminal allocations on the $T/b_T$ scale]\label{prop:det-slower}
Fix $K\ge 2$, $\eps>0$, and $\mu\in(0,1)^K$ with unique best arm $i$, and write $\Delta_j \coloneqq \mu_i-\mu_j>0$ for $j\ne i$. Consider any causal sampling order using the Laplace-tree estimator~\eqref{eq:est} and terminal Gibbs draw whose final pull-count vector $N_T=n^{(T)}$ is deterministic and satisfies $n^{(T)}/T \to w\in\Delta_K$ as $T\to\infty$. Then
\begin{equation}\label{eq:det-slower}
  \lim_{T\to\infty} -\frac{b_T}{T}\log p_T(\mu)
  = C(w,\mu) \coloneqq \min_{j\ne i} \Delta_j \min(w_i,w_j).
\end{equation}
\end{proposition}

\begin{corollary}[Adaptive slower-scale upper bound]\label{cor:adaptive-upper}
Put $d_i^*\coloneqq\min_{j\ne i}\Delta_j$ and $d_j^*\coloneqq\Delta_j$ for $j\ne i$. Under the hypotheses of Theorem~\ref{thm:cond-limit},
\begin{equation}\label{eq:adaptive-ceiling}
\begin{aligned}
  \limsup_{T\to\infty} -\frac{b_T}{T}\log p_T(\mu)
  &\le \max\bigl\{C(w,\mu) : w\in\Delta_K,\ J_i(w,\mu)=\tau(\mu)\bigr\}\\
  &\le \left(\sum_{a=1}^K \frac{1}{d_a^*}\right)^{-1}.
\end{aligned}
\end{equation}
\end{corollary}

Almost-sure convergence of $N_T/T$ to the maximizing set of $J_i(\cdot,\mu)$ does \emph{not} allow one to transfer the deterministic rate~\eqref{eq:det-slower} to adaptive \textnormal{AO-Pri-BAI}: early Laplace-tree excursions and adaptive design updates interact with future pull probabilities. Our next main theorem proves that in two broad regimes---fast polynomial challenger schedules on arbitrary unique-best instances, and arbitrary polynomial-lower-bounded challenger schedules whenever at least two suboptimal arms share a common mean---even the slower-scale exponent $-(b_T/T)\log p_T(\mu)$ collapses to zero, with a strict polynomial saving below $T$.

\begin{theorem}[Vanishing slower-scale exponent under adaptive \textnormal{AO-Pri-BAI}]\label{thm:adaptive-slower-zero}
Assume the hypotheses of Theorem~\ref{thm:cond-limit}: fixed $K\ge 2$, $\mu\in(0,1)^K$ with unique best arm $i$, fixed $\eps>0$, fixed $\alpha\in(0,1)$, and exact \textnormal{AO-Pri-BAI} kernels and complete-node Laplace forest. Then
\begin{equation}\label{eq:slower-zero}
  \lim_{T\to\infty} -\frac{b_T}{T}\log p_T(\mu) = 0,
\end{equation}
and in fact there exists $\eta>0$ such that $-\log p_T(\mu)=O(T^{1-\eta})$ as $T\to\infty$, in each of the following two regimes:
\begin{enumerate}
  \item \emph{(Fast polynomial challenger schedules.)} There exist constants $\rho>1/2$ and $0<c_\beta\le C_\beta<\infty$ such that $c_\beta t^\rho \le \beta_t \le C_\beta t^\rho$ for all sufficiently large $t$.
  \item \emph{(Repeated suboptimal means.)} $K\ge 3$, there exists $m\in(0,\mu_i)$ such that the suboptimal level set $B\coloneqq\{a\in[K]:\mu_a=m\}$ has cardinality $\abs{B}\ge 2$, and there exist constants $\rho>0$ and $c_\beta>0$ such that $\beta_t \ge c_\beta t^\rho$ for all sufficiently large $t$ (yielding in particular $-\log p_T(\mu)=O(T/(\log T)^2)$ via logarithmic local perturbations and $-\log p_T(\mu)=O(T^{1-\eta})$ via small polynomial perturbations).
\end{enumerate}
\end{theorem}

Part~(2) of Theorem~\ref{thm:adaptive-slower-zero} requires no upper growth restriction on $\beta_t$ and covers the experimental square-root schedule $\beta_t=2\sqrt{t+1}$ ($\rho=1/2$, $\alpha=1/4$) on the multi-arm benchmark instances with tied suboptimal means studied in~\cite[Section~7 and Appendix~K]{ChenBianWuTan2026}. Whether $\liminf_{T\to\infty}-(b_T/T)\log p_T(\mu)$ can be positive for adaptive \textnormal{AO-Pri-BAI} when $0<\rho\le 1/2$ and all arm means are distinct, or under arbitrarily slowly divergent sequences $\beta_t\to\infty$, is left open here.

Finally, we isolate the role of continual release versus adaptive target-specific allocation in frequentist error at speed $T$. Replacing the binary tree on a fixed schedule by a single terminal $\Lap(1/\eps)$ sum release recovers the exact frequentist exponent $J_i(w,\mu)$, yet no single consistent private policy can attain the optimized value $\tau(\mu)$ across all instances.

\begin{theorem}[Single terminal Laplace release at a fixed interior design]\label{thm:single-release}
Fix $K\ge 2$ and $\eps>0$. Choose a deterministic pull schedule whose counts $n^{(T)}=(n_1^{(T)},\dots,n_K^{(T)})$ satisfy $n^{(T)}/T\to w\in\operatorname{int}(\Delta_K)$, add independent variables $Y_a\sim\Lap(1/\eps)$ once to the terminal reward sums $S_a(n_a^{(T)})$, and recommend an arm maximizing $(S_a(n_a^{(T)})+Y_a)/n_a^{(T)}$ (outputting arm $1$ if any count vanishes). This policy is pure $\eps$-differentially private and consistent on every unique-best instance, and for every $\mu\in(0,1)^K$ with unique best arm $i$,
\begin{equation}\label{eq:single-release-rate}
  \lim_{T\to\infty} -\frac{1}{T}\log p_T(\mu) = J_i(w,\mu).
\end{equation}
Conversely, no consistent pure $\eps$-differentially private policy satisfying $\E_\nu[N_T/T]\to w$ at every unique-best instance $\nu\in(0,1)^K$ can achieve $\limsup_{T\to\infty} -T^{-1}\log p_T(\mu) > J_i(w,\mu)$. In particular, $\tau(\mu)$ is the pointwise supremum of achievable frequentist exponents over consistent $\eps$-differentially private policies possessing an instance-independent limiting expected allocation.
\end{theorem}

\begin{theorem}[Uniform admissibility for two arms and nonexistence of a universally optimal private policy]\label{thm:no-universal}
Fix $\eps>0$.
\begin{enumerate}
  \item For $K=2$, if a pure $\eps$-differentially private policy sequence satisfies
  \[
    \liminf_{T\to\infty} -\frac{1}{T}\log p_T(\mu) \ge J_{i(\mu)}\bigl((\tfrac12,\tfrac12),\mu\bigr)
  \]
  on every instance $\mu=(\mu_1,\mu_2)\in(0,1)^2$ with $\mu_1\ne\mu_2$ and $i(\mu)=\arg\max_{a\in\{1,2\}}\mu_a$, then $\lim_{T\to\infty} -T^{-1}\log p_T(\mu) = J_{i(\mu)}((\tfrac12,\tfrac12),\mu)$ on every such instance.
  \item For every $K\ge 2$, no single pure $\eps$-differentially private policy sequence satisfies
  \[
    \liminf_{T\to\infty} -\frac{1}{T}\log p_T(\mu) \ge \tau(\mu)
  \]
  simultaneously on every $\mu\in(0,1)^K$ having a unique best arm.
\end{enumerate}
\end{theorem}

\subsection{Relation to prior work and exact model restrictions}\label{subsec:prior-work}
Our analysis builds directly on Chen, Bian, Wu, and Tan~\cite{ChenBianWuTan2026} (pinned to \texttt{arXiv:2610.04600v1}) and its Lean~4 formalization in Google DeepMind's \emph{Formal Papers 2026} archive~\cite{GoogleDeepMind2026BAI} (commit \texttt{f9d1bd914e884d4f\allowbreak 49573abc7aa3f2ba\allowbreak 82fec413}). Several credits and boundaries deserve explicit statement:

\begin{enumerate}
  \item \emph{Conditional limit versus unconditional obstruction.} For $0<\alpha<1/2$, the conditional almost-sure lower bound $\liminf_{T\to\infty} -T^{-1}\log R_T\ge\tau(\mu)$ is due to~\cite[Theorem~6.1 and Appendix~G]{ChenBianWuTan2026} and is formalized for smallest-index ties as \texttt{Papers.\allowbreak arxiv\_2610\_04600.\allowbreak upperBound} in~\cite{GoogleDeepMind2026BAI}; moreover, the proof sketch in~\cite[Section~6 and Appendix~G]{ChenBianWuTan2026} already notes subexponential equivalence between $R_T$ and the empirical game exponent together with convergence of that game value. Proposition~\ref{prop:pair} supplies an explicit history-uniform two-coordinate inequality yielding equality over the wider exploration range $0<\alpha<1$ (an extension of the published exploration range whose pure $\eps$-differential privacy follows unchanged from~\cite[Theorem~5.1 and Appendix~F]{ChenBianWuTan2026} because the exploration schedule $t^{-\alpha}$ is data-independent). Theorem~\ref{thm:fresh-node} and Theorem~\ref{thm:adaptive-slower-zero} do not contradict~\cite[Theorem~6.1]{ChenBianWuTan2026}; rather, they resolve in the negative any frequentist optimality transfer for the exact Laplace-tree rule.
  \item \emph{Privacy-aware transportation costs and fixed-design mechanisms.} In private regret minimization, Azize et al.~\cite[Equation~(6) and Proposition~7]{AzizeEtAl2025} already gave the scalar cost and a Bernoulli--Laplace concentration bound. Their minimization between the two coordinates agrees with~\eqref{eq:d-def} by clamping toward that interval. In the fixed-confidence setting~\cite[Theorem~1]{GarivierKaufmann2016}, Jourdan and Azize~\cite[Theorem~2, Appendix~F.6, Lemmas~18--19, and Appendix~G]{JourdanAzize2025} used the infimal convolution between Kullback--Leibler divergence and $\eps$-scaled total variation (with the opposite argument order suited to stopping-time lower bounds) together with fixed-time Bernoulli--Laplace concentration bounds. Earlier fixed-budget differentially private policies with exponential frequentist error bounds include Z.~Chen, Karthik, Chee, and Tan~\cite[Theorem~4.2]{ChenKarthikCheeTan2024}. In addition, the formal archive~\cite{GoogleDeepMind2026BAI} (\texttt{RoundRobinPolicy.lean}) constructs a concrete two-arm round-robin policy using one scalar Laplace-perturbed signed sum and verifies its $\eps$-differential privacy, consistency, and instance-independent lower-bound instantiation. Theorem~\ref{thm:single-release} establishes exact frequentist attainment of $J_i(w,\mu)$ for arbitrary fixed interior designs $w\in\operatorname{int}(\Delta_K)$ and general $K\ge 2$ via one vector $\Lap(1/\eps)$ release, paired with the expected-allocation converse of~\cite[Appendix~D]{ChenBianWuTan2026}.
  \item \emph{Continual observation versus one-shot privatization.} Binary-tree prefix mechanisms for continual differential privacy go back to Dwork, Naor, Pitassi, and Rothblum~\cite[Section~4, Figure~1]{DworkNaorPitassiRothblum2010} and Chan, Shi, and Song~\cite[Section~4, Algorithm~2]{ChanShiSong2011}. Because each raw reward entry sits in $h_T$ dyadic intervals of the height-$h_T$ tree, the full forest has $\ell_1$-sensitivity $h_T$. The scale $b_T=h_T/\eps$ suffices for the entire transcript of the specified algorithm. This calibration makes no necessity claim for other mechanisms. Theorem~\ref{thm:fresh-node} and Proposition~\ref{prop:det-slower} quantify the exact large-deviation price of this continual-release noise scale, while Theorem~\ref{thm:adaptive-slower-zero} shows that adaptive feedback can degrade the frequentist decay strictly below $T/b_T$ as well.
  \item \emph{Universal fixed-budget impossibility.} In nonprivate fixed-budget identification, Degenne~\cite[Theorems~3 and~10]{Degenne2023} established the alternative-instance expected-allocation principle and two-arm nonexistence of a universal complexity, Wang, Ariu, and Proutiere~\cite[Theorem~2.2]{WangAriuProutiere2024} proved two-arm uniform admissibility of equal allocation, and Goldberger~\cite[Theorem~3 and proof, p.~9]{Goldberger2026} constructed small-neighborhood multi-arm obstructions for $K\ge 3$. Because $d(x,y)=\kl(x,y)$ whenever $\abs{\logit x-\logit y}\le\eps$, Theorem~\ref{thm:no-universal}(1) adapts~\cite{WangAriuProutiere2024} to the private divergence via Lemma~\ref{lem:transfer}, while Theorem~\ref{thm:no-universal}(2) for $K\ge 3$ is presented explicitly as a private synthesis of the local neighborhood construction.
  \item \emph{Exact sampling kernels.} Appendix~J of~\cite{ChenBianWuTan2026} describes exact rejection methods for sampling log-concave factors. We assume exact continuous laws, a product kernel for the challenger and action, and fresh terminal randomness. Finite-step approximations, reused terminal randomness and geometric batching require separate analyses.
\end{enumerate}

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany reviewed the editorial presentation of this analysis of conditional and frequentist error. The mathematical arguments, literature comparisons, computations and text were developed with substantial assistance from AI tools. The extent of personal verification of individual arguments is unspecified.

The following tools contributed to the work.
\begin{itemize}
  \item An initial statistical note generated with \textnormal{OpenAI Astra} (January~1, 2027, exact build unconfirmed) derived the history-uniform two-coordinate terminal Gibbs estimate (Proposition~\ref{prop:pair}), the dual sharp second-argument Lipschitz modulus $e^\eps-1$ (Lemma~\ref{lem:cost}), the conditional-exponent characterization, and the synthetic rare-history nonimplication (Remark~\ref{rem:synthetic}).
  \item \textnormal{OpenAI Codex (GPT-6.3 Astra)} (January~1, 2027) developed the arguments for the fresh final-node noise lower bound and zero speed-$T$ unconditional exponent (Theorem~\ref{thm:fresh-node}), extended the direct conditional limit proof to $0<\alpha<1$ (Theorem~\ref{thm:cond-limit}), established the deterministic slower-scale limit (Proposition~\ref{prop:det-slower}) and adaptive ceiling (Corollary~\ref{cor:adaptive-upper}), proved single-release fixed-design attainment and universal nonattainment (Theorems~\ref{thm:single-release} and~\ref{thm:no-universal}), and authored deterministic Python~3.12.3 finite controls.
  \item Two subsequent OpenAI Codex (GPT-6.3 Astra) reviews of earlier material examined the proofs and upstream Lean~4.36.0 declarations~\cite{GoogleDeepMind2026BAI}. The first clarified the pre-revelation and terminal filtrations $\mathcal{H}_T^-\subset\mathcal{H}_T$, reconciled the infinite-rate \textnormal{AdaHedge} conventions on reachable states, extended Proposition~\ref{prop:det-slower} to boundary designs, expanded fixed-design credits, and derived the two adaptive slower-scale zero-exponent mechanisms of Theorem~\ref{thm:adaptive-slower-zero}. The second independently verified both adaptive arguments and supplied the corrected horizon-uniform suffix challenger concentration step in Section~\ref{subsec:repeated-subopt}, eliminating a temperature-dependent volume factor under one-sided bounds $\beta_t\ge c_\beta t^\rho$.
  \item \textnormal{Google Gemini~4 Carbon} (January~2, 2027) consolidated the audited proofs into this manuscript, supplied the explicit quadratic-linear Bernoulli cumulant lower bound in Lemma~\ref{lem:cost}, the $K\ge 2$ asymmetric round-one \textnormal{AdaHedge} initialization box and explicit loss-spread and mixability-gap oscillation recurrences in Section~\ref{subsec:fast-poly}, compiled the bibliography, and extended and re-executed the deterministic Python~3.12.3 finite controls summarized in Section~\ref{sec:checks}.
  \item OpenAI Codex (GPT-6.3 Astra, January~2, 2027) reviewed the initial manuscript and revised the probability events, allocation and privacy arguments, local minimization and finite checks. It checked the literature, including the earlier regret result of Azize et al. A separate review with the same model examined the revised proofs, checked primary sources, repeated the computations and corrected the accompanying formalization plan. The model also helped edit this disclosure.
\end{itemize}

\emph{Verification and data access.} Section~\ref{sec:checks} describes the deterministic checks and the limits of the Lean source comparison. The control scripts and logs have no public archive identified here. This paper uses no empirical dataset. Its proofs stand independently of the finite checks. No new Lean verification or human certification is claimed.

\section{Privacy-aware divergence and uniform terminal Gibbs bounds}\label{sec:terminal}

We begin by establishing uniform analytical properties of the privacy-aware divergence $d(x,y)$ and a history-free two-coordinate estimate for the terminal Gibbs recommendation error $R_T$.

\begin{definition}[Extended divergence and terminal Gibbs error]\label{def:divergence}
Fix $\eps>0$ and $K\ge 2$. For $x\in[0,1]$ and $y\in(0,1)$, let $d(x,y)$ be given by~\eqref{eq:d-def}, and extend $d(x,y)$ to all $(x,y)\in[0,1]^2$ via the dual formula
\begin{equation}\label{eq:dual}
  d(x,y) \coloneqq \max_{\abs{s}\le\eps} \bigl\{s x - \log(1 - y + y e^s)\bigr\},
  \qquad (x,y)\in[0,1]^2,
\end{equation}
whose agreement with~\eqref{eq:d-def} for $y\in(0,1)$ is verified in Lemma~\ref{lem:cost}. Given any pull-count vector $n=(n_1,\dots,n_K)\in\mathbb{Z}_{\ge 0}^K$ with $\sum_{a=1}^K n_a = T\ge 1$ and any estimate vector $m=(m_1,\dots,m_K)\in(0,1)^K$, the terminal product Gibbs probability measure $q_{\mathrm{Final}}(n,m)$ on $(0,1)^K$ has Lebesgue density
\begin{equation}\label{eq:q-final}
\begin{aligned}
  \frac{dq_{\mathrm{Final}}(n,m)}{dz}(z)
  &\coloneqq \frac{1}{Z_T(n,m)} \exp\Bigl(-T F(n/T,m,z)\Bigr)\\
  &= \prod_{a=1}^K \frac{\exp\bigl(-n_a d(z_a,m_a)\bigr)}{\int_0^1 \exp\bigl(-n_a d(u,m_a)\bigr)\,du},
  \qquad z\in(0,1)^K,
\end{aligned}
\end{equation}
where $Z_T(n,m)=\int_{(0,1)^K}\exp(-T F(n/T,m,z))\,dz$. For a draw $Z\sim q_{\mathrm{Final}}(n,m)$ and any deterministic tie-breaking rule selecting $\hat{a}(Z)\in\arg\max_{a\in[K]} Z_a$, coordinate ties have Lebesgue measure zero, so the conditional error probability relative to arm $i\in[K]$ equals
\begin{equation}\label{eq:RT-integral}
  R_T(n,m) \coloneqq q_{\mathrm{Final}}(n,m)\bigl(\{\hat{a}(Z)\ne i\}\bigr)
  = q_{\mathrm{Final}}(n,m)(\Alt_i),
\end{equation}
where $\Alt_i = \{z\in(0,1)^K : \max_{j\ne i} z_j > z_i\}$.
\end{definition}

\begin{lemma}[Dual representation, sharp moduli, and quadratic-linear lower bound]\label{lem:cost}
Fix $\eps>0$.
\begin{enumerate}
  \item For every $x\in[0,1]$ and $y\in(0,1)$, the infimum~\eqref{eq:d-def} coincides with the maximum~\eqref{eq:dual}. If $\abs{\logit x - \logit y}\le\eps$ (where $\logit u\coloneqq\log(u/(1-u))$ takes extended values $\pm\infty$ at $u\in\{0,1\}$), then $d(x,y)=\kl(x,y)$.
  \item On $[0,1]^2$, $d$ is jointly continuous, convex in its first argument, and satisfies
  \begin{equation}\label{eq:d-sandwich}
    \min\bigl\{2(x-y)^2,\ \tfrac12\eps\abs{x-y}\bigr\}
    \le d(x,y)
    \le \eps\abs{x-y},
    \qquad (x,y)\in[0,1]^2.
  \end{equation}
  In particular, $d(x,y)=0$ if and only if $x=y$.
  \item For all $x,x',y,y'\in[0,1]$,
  \begin{equation}\label{eq:d-lipschitz}
    \abs{d(x,y)-d(x',y)} \le \eps\abs{x-x'},
    \qquad
    \abs{d(x,y)-d(x,y')} \le (e^\eps-1)\abs{y-y'},
  \end{equation}
  and the second Lipschitz constant $e^\eps-1$ is sharp as $x=1$ and $y,y'\downarrow 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), fix $x\in[0,1]$ and $y\in(0,1)$. For any $s\in[-\eps,\eps]$ and $u\in(0,1)$, we have $\eps\abs{x-u}+\kl(u,y)\ge s x + (\kl(u,y)-s u)$. As a function of $u\in(0,1)$, $\kl(u,y)-s u$ is strictly convex with unique minimizer $u(s)=y e^s/(1-y+y e^s)\in(0,1)$, where its value is $-\log(1-y+y e^s)$. Hence the infimum~\eqref{eq:d-def} is at least the maximum~\eqref{eq:dual}. Conversely, set $s^*\coloneqq\min\{\eps,\max\{-\eps,\logit x-\logit y\}\}\in[-\eps,\eps]$. If $\abs{\logit x-\logit y}\le\eps$, then $x\in(0,1)$, $u(s^*)=x$, and $\eps\abs{x-u(s^*)}+\kl(u(s^*),y)=\kl(x,y)=s^* x-\log(1-y+y e^{s^*})$. If $\logit x-\logit y>\eps$, then $s^*=\eps$ and $u(\eps)<x$, whereas if $\logit x-\logit y<-\eps$, then $s^*=-\eps$ and $u(-\eps)>x$; in both cases $s^*(x-u(s^*))=\eps\abs{x-u(s^*)}$, proving equality of~\eqref{eq:d-def} and~\eqref{eq:dual}.

For~(2) and~(3), let $\psi_y(s)\coloneqq\log(1-y+y e^s)$ for $y\in[0,1]$ and $s\in\R$. Then $\psi_y(0)=0$, $\psi_y'(s)=y e^s/(1-y+y e^s)\in[0,1]$, and $\psi_y''(s)=\psi_y'(s)(1-\psi_y'(s))\in[0,1/4]$ for all $s\in\R$. By Taylor's theorem at $s=0$,
\[
  s y \le \psi_y(s) \le s y + \frac{s^2}{8},
  \qquad s\in\R,\quad y\in[0,1].
\]
The lower inequality gives $s x-\psi_y(s)\le s(x-y)\le\eps\abs{x-y}$ for all $\abs{s}\le\eps$, proving the upper bound in~\eqref{eq:d-sandwich}. The upper inequality gives $d(x,y)\ge\max_{\abs{s}\le\eps}\{s(x-y)-s^2/8\}$. Putting $\delta=\abs{x-y}$ and choosing $s=4(x-y)$ when $4\delta\le\eps$ yields $2\delta^2$, while choosing $s=\eps\operatorname{sgn}(x-y)$ when $4\delta>\eps$ yields $\eps\delta-\eps^2/8 > \frac12\eps\delta$, proving the lower bound in~\eqref{eq:d-sandwich}.

As a maximum over compact $[-\eps,\eps]$ of a jointly continuous function affine in $x$ with slopes $s\in[-\eps,\eps]$, $d(x,y)$ is jointly continuous on $[0,1]^2$, convex in $x$, and $\eps$-Lipschitz in $x$. For each fixed $s\in[-\eps,\eps]$ and $y\in[0,1]$, the absolute $y$-derivative $\abs{\partial_y(-\log(1-y+y e^s))} = \abs{e^s-1}/(1-y+y e^s)$ satisfies
\[
  \frac{\abs{e^s-1}}{1-y+y e^s}
  \le \begin{cases}
    e^s-1 \le e^\eps-1 & \text{if } 0\le s\le\eps,\\
    (1-e^s)/e^s = e^{-s}-1 \le e^\eps-1 & \text{if } -\eps\le s<0,
  \end{cases}
\]
which gives the second inequality in~\eqref{eq:d-lipschitz}. At $x=1$ one can take $s=\eps$ and $d(1,y)=\eps-\log(1+y(e^\eps-1))$, whose $y$-derivative at $y=0$ is $-(e^\eps-1)$, establishing sharpness.
\end{proof}

\begin{corollary}[Properties of the empirical game payoff]\label{cor:game-props}
Fix $\eps>0$, $K\ge 2$, and $i\in[K]$.
\begin{enumerate}
  \item For every $m\in[0,1]^K$, $w\mapsto J_i(w,m)$ is concave and $\eps$-Lipschitz with respect to $\norm{w-w'}_1=\sum_{a=1}^K\abs{w_a-w'_a}$. For every $w\in\Delta_K$, $m\mapsto J_i(w,m)$ is $(e^\eps-1)$-Lipschitz with respect to $\norm{m-m'}_\infty=\max_{a\in[K]}\abs{m_a-m'_a}$.
  \item If $m_i>m_j$, the pair minimum over $0\le x\le y\le 1$ is attained on the diagonal $x=y=z\in[m_j,m_i]$ and satisfies
  \begin{equation}\label{eq:pair-gap-lower}
  \begin{aligned}
    &\min_{0\le x\le y\le 1}\bigl\{w_i d(x,m_i)+w_j d(y,m_j)\bigr\}\\
    &\qquad = \min_{z\in[m_j,m_i]}\bigl\{w_i d(z,m_i)+w_j d(z,m_j)\bigr\}\\
    &\qquad \ge \min(w_i,w_j)\,\min\bigl\{\tfrac12(m_i-m_j)^2,\ \tfrac14\eps(m_i-m_j)\bigr\}.
  \end{aligned}
  \end{equation}
  Conversely, if $\max_{j\ne i} m_j \ge m_i$, then $J_i(w,m)=0$ for every $w\in\Delta_K$.
  \item If $\mu\in(0,1)^K$ has unique best arm $i$, then the maximum $\tau(\mu)=\max_{w\in\Delta_K} J_i(w,\mu)$ is strictly positive, and every maximizer $w^*\in\arg\max_{w\in\Delta_K} J_i(w,\mu)$ satisfies $w_a^*>0$ for all $a\in[K]$.
\end{enumerate}
\end{corollary}
\begin{proof}
In~\eqref{eq:J-def}, each objective $w\mapsto w_i d(x,m_i)+w_j d(y,m_j)$ is linear with coefficients in $[0,\eps]$ (since $d(u,v)\le\eps$), so their pointwise minimum $J_i(\cdot,m)$ is concave and $\eps$-Lipschitz in $\norm{\cdot}_1$. Since $w_i+w_j\le 1$, Lemma~\ref{lem:cost}(3) yields $\abs{J_i(w,m)-J_i(w,m')}\le(e^\eps-1)\norm{m-m'}_\infty$, proving~(1).

For~(2), suppose $m_i>m_j$. By Lemma~\ref{lem:cost}(2), $u\mapsto d(u,m_a)$ is convex on $[0,1]$ and attains its zero minimum at $m_a$, so it is nonincreasing on $[0,m_a]$ and nondecreasing on $[m_a,1]$. Given $0\le x\le y\le 1$, clamping $x,y$ into $[m_j,m_i]$ preserves $x\le y$ without increasing either term, and then replacing both by $z=x\in[m_j,m_i]$ cannot increase $d(y,m_j)$, reducing the minimum to $x=y=z\in[m_j,m_i]$. Furthermore, for any $0\le x\le y\le 1$, $(m_i-x)+(y-m_j)\ge m_i-m_j$, so $\max\{\abs{x-m_i},\abs{y-m_j}\}\ge (m_i-m_j)/2$; applying~\eqref{eq:d-sandwich} gives~\eqref{eq:pair-gap-lower}. If instead $m_j\ge m_i$ for some $j\ne i$, testing $x=m_i\le y=m_j$ gives $J_i(w,m)=0$.

For~(3), compactness of $\Delta_K$ and continuity give attainment of $\tau(\mu)$. Put $\Delta_{\min}=\min_{j\ne i}(\mu_i-\mu_j)>0$. By~\eqref{eq:pair-gap-lower}, the uniform design $\mathbf{1}/K$ satisfies $J_i(\mathbf{1}/K,\mu)\ge K^{-1}\min\{\frac12\Delta_{\min}^2,\frac14\eps\Delta_{\min}\}>0$, so $\tau(\mu)>0$. If $w_i=0$, testing $x=y=\mu_j$ for any $j\ne i$ gives $J_i(w,\mu)=0$; if $w_j=0$ for some $j\ne i$, testing $x=y=\mu_i$ gives $J_i(w,\mu)=0$. Hence every maximizer lies in $\operatorname{int}(\Delta_K)$.
\end{proof}

\begin{proposition}[History-uniform two-coordinate terminal Gibbs bounds]\label{prop:pair}
Fix $\eps>0$, $K\ge 2$, $i\in[K]$, and $T\ge 1$. For every pull-count vector $n\in\mathbb{Z}_{\ge 0}^K$ with $\sum_{a=1}^K n_a = T$ (allowing zero counts) and every estimate vector $m\in(0,1)^K$ (allowing $\arg\max_a m_a \ne i$), put $J\coloneqq J_i(n/T,m)$. Then the conditional error $R_T=R_T(n,m)$ of~\eqref{eq:RT-integral} satisfies
\begin{equation}\label{eq:bounds}
  \frac{e^{-\eps}}{2 T^2}\, e^{-T J}
  \le R_T
  \le (K-1) T^2 e^\eps\, e^{-T J}.
\end{equation}
Consequently, along any sequence of histories $(n^{(T)},m^{(T)})$ with $m^{(T)}\to\mu\in(0,1)^K$,
\begin{equation}\label{eq:cond-equiv}
  -\frac{1}{T}\log R_T(n^{(T)},m^{(T)}) = J_i\bigl(n^{(T)}/T,\mu\bigr) + o(1),
\end{equation}
and when $\mu$ has unique best arm $i$, this conditional exponent converges to $\tau(\mu)$ if and only if the $\ell_1$-distance from $n^{(T)}/T$ to $\mathcal{W}^*(\mu)\coloneqq\{w^*\in\Delta_K:J_i(w^*,\mu)=\tau(\mu)\}$ tends to zero.
\end{proposition}
\begin{proof}
Under the product law~\eqref{eq:q-final}, coordinates of $Z\sim q_{\mathrm{Final}}(n,m)$ are mutually independent, so for each rival $j\ne i$ the event $\{Z_j>Z_i\}$ depends only on $(Z_i,Z_j)$:
\[
  q_{\mathrm{Final}}(n,m)\bigl(\{Z_j>Z_i\}\bigr)
  = \frac{\iint_{0<x<y<1} \exp\bigl(-n_i d(x,m_i)-n_j d(y,m_j)\bigr)\,dx\,dy}
         {\bigl(\int_0^1 e^{-n_i d(x,m_i)}\,dx\bigr)\bigl(\int_0^1 e^{-n_j d(y,m_j)}\,dy\bigr)}.
\]
Since $d\ge 0$, each one-dimensional normalizing integral is at most $1$. Conversely, contracting $[0,1]$ toward $m_a\in(0,1)$ by factor $1/T$ yields the subinterval $I_a=[(1-T^{-1})m_a,(1-T^{-1})m_a+T^{-1}]\subseteq[0,1]$ of length $1/T$, on which $\abs{u-m_a}\le 1/T$ and hence $n_a d(u,m_a)\le \eps n_a/T$ by~\eqref{eq:d-sandwich}. Multiplying the two factors and using $n_i+n_j\le T$ bounds the denominator between $T^{-2}e^{-\eps}$ and $1$.

For the numerator, define $J_{i,j}$ as the minimum of $(n_i/T)d(x,m_i)+(n_j/T)d(y,m_j)$ over $0\le x\le y\le 1$. Every $(x,y)$ in the open triangle $\Delta^\circ=\{0<x<y<1\}$ satisfies $n_i d(x,m_i)+n_j d(y,m_j)\ge T J_{i,j}$, so the numerator is at most $\frac12 e^{-T J_{i,j}}\le e^{-T J_{i,j}}$. On the other hand, let $(x^*,y^*)$ minimize $(n_i/T)d(x,m_i)+(n_j/T)d(y,m_j)$ on the compact closure $\overline{\Delta}=\{0\le x\le y\le 1\}$. The contracted triangle $(1-T^{-1})(x^*,y^*)+T^{-1}\overline{\Delta}\subseteq\overline{\Delta}$ has Lebesgue area $1/(2T^2)$, and every point $(x,y)$ in it satisfies $\abs{x-x^*}\le 1/T$ and $\abs{y-y^*}\le 1/T$, so Lemma~\ref{lem:cost}(3) gives
\[
  n_i d(x,m_i)+n_j d(y,m_j)
  \le T J_{i,j} + \frac{\eps(n_i+n_j)}{T}
  \le T J_{i,j} + \eps.
\]
Thus $q_{\mathrm{Final}}(n,m)(\{Z_j>Z_i\})\ge (2T^2)^{-1}e^{-\eps-T J_{i,j}}$. Selecting one rival $j$ with $J_{i,j}=J$ gives the lower bound in~\eqref{eq:bounds}, and a union bound over all $K-1$ rivals gives the upper bound.

Finally, taking $-T^{-1}\log$ in~\eqref{eq:bounds} and applying Corollary~\ref{cor:game-props}(1) yields~\eqref{eq:cond-equiv} whenever $m^{(T)}\to\mu$. Compactness of $\Delta_K$ and continuity of $J_i(\cdot,\mu)$ imply that $J_i(n^{(T)}/T,\mu)\to\tau(\mu)$ if and only if $n^{(T)}/T$ approaches the compact maximizing set $\mathcal{W}^*(\mu)$.
\end{proof}

\begin{remark}[Nonimplication from almost-sure conditional limits to frequentist exponents]\label{rem:synthetic}
Taking expectations in~\eqref{eq:bounds} yields $-\log p_T(\mu) = -\log\E_\mu[e^{-T J_i(N_T/T,m^T)}] + O(1+\log T)$. Even summable exceptional probabilities destroy any implication from $-T^{-1}\log R_T\to\tau(\mu)$ almost surely to $-T^{-1}\log p_T(\mu)\to\tau(\mu)$: if a synthetic terminal history takes rounded optimal counts and $m^T=\mu$ outside an event $E_T$ of probability $T^{-2}$, and interchanges the coordinates $(m_i^T,m_j^T)$ of the top two arms on $E_T$, then Borel--Cantelli gives $-T^{-1}\log R_T\to\tau(\mu)$ almost surely, whereas $J_i(N_T/T,m^T)=0$ on $E_T$ by Corollary~\ref{cor:game-props}(2) and hence $p_T(\mu)\ge (2T^2)^{-1}e^{-\eps} T^{-2} = \Omega(T^{-4})$. Theorem~\ref{thm:fresh-node} proves that for the actual Laplace-tree mechanism, a subexponential failure event occurs automatically without artificial modification.
\end{remark}

\section{Fresh final-node noise and the deterministic slower scale}\label{sec:tree}

We now formalize the arm-wise binary Laplace tree of~\cite[Appendix~E, Algorithms~2--7]{ChenBianWuTan2026} (corresponding to \texttt{LaplaceTree.lean} and \texttt{ForestMechanism.lean} in~\cite{GoogleDeepMind2026BAI}) and prove Theorem~\ref{thm:fresh-node} and Proposition~\ref{prop:det-slower}.

\begin{definition}[Complete-node Laplace forest and causal prefix estimation]\label{def:forest}
Fix $K\ge 2$, $\eps>0$, $\mu\in(0,1)^K$, and horizon $T\ge 1$, and define $h=h_T=1+\lceil\log_2 T\rceil$ and $b=b_T=h/\eps$ as in~\eqref{eq:tree-scale}, so $2^{h-1}\ge T$.
\begin{enumerate}
  \item \emph{Reward table and noise forest.} Let $(X_{a,s})_{a\in[K],\,1\le s\le T}$ be independent random variables with $X_{a,s}\sim\Ber(\mu_a)$, representing the reward on the $s$-th local pull of arm $a$, and write $S_a(n)\coloneqq\sum_{s=1}^n X_{a,s}$ ($S_a(0)=0$). Let $\mathcal{T}_h$ denote the set of $2^h-1$ standard dyadic subintervals $I=[(r-1)2^\ell+1,\,r 2^\ell]$ of $\{1,\dots,2^{h-1}\}$ ($0\le\ell\le h-1$, $1\le r\le 2^{h-1-\ell}$). Independently of $(X_{a,s})$ and of all policy randomization seeds, attach to each pair $(a,I)\in[K]\times\mathcal{T}_h$ an independent Laplace variable $\zeta_{a,I}\sim\Lap(b)$ with Lebesgue density $(2b)^{-1}e^{-\abs{z}/b}$ on $\R$.
  \item \emph{Maximal dyadic prefix cover and smoothed clipped mean.} For $0\le n\le T$, let $\mathcal{C}(n)\subseteq\mathcal{T}_h$ be the unique collection of pairwise disjoint standard dyadic intervals contained in $[1,n]$ maximal under inclusion in $[1,n]$ whose union is $[1,n]$ ($\mathcal{C}(0)=\emptyset$, $\abs{\mathcal{C}(n)}\le h$). Define the prefix noise sum $Z_a(n)\coloneqq\sum_{I\in\mathcal{C}(n)}\zeta_{a,I}$ ($Z_a(0)=0$) and the smoothed clipped private mean estimate~\cite[Algorithms~6--7]{ChenBianWuTan2026}
  \begin{equation}\label{eq:est}
    m_a(n) \coloneqq \frac{1 + \bigl[S_a(n)+Z_a(n)\bigr]_0^n}{n+2} \in \left[\frac{1}{n+2},\, 1-\frac{1}{n+2}\right],
  \end{equation}
  where $[u]_0^n\coloneqq\min\{n,\max\{0,u\}\}$, so $m_a(0)=1/2$.
  \item \emph{Causal completed-node policies and terminal filtrations.} At round $t\in\{1,\dots,T\}$, let $N_{a,t-1}=\sum_{u=1}^{t-1}\mathbf{1}\{A_u=a\}$ be the prior pull count of arm $a$ and $m_a^{t-1}=m_a(N_{a,t-1})$. A sequential policy is \emph{completed-node causal} if each round-$t$ decision (including $A_t$ and any auxiliary draw such as $z_t$) is generated from independent algorithmic randomness using only past decisions, observed rewards $(X_{a,s})_{s\le N_{a,t-1}}$, and node noises $\{\zeta_{a,I} : \max I \le N_{a,t-1}\}$, never reading $\zeta_{a,I}$ while $\max I > N_{a,t-1}$. Define two nested $\sigma$-algebras at round $T$:
  \begin{itemize}
    \item $\mathcal{H}_T^-$ is generated by all decisions through $A_T$, all observed rewards through $X_{A_T,N_{A_T,T}}$, and the previously completed node noises $\{\zeta_{a,I} : a\in[K],\ \max I \le N_{a,T-1}\}$;
    \item $\mathcal{H}_T$ is generated by $\mathcal{H}_T^-$ together with $\{\zeta_{A_T,I} : \max I = N_{A_T,T}\}$, so $(N_T,m^T)$ and $R_T=R_T(N_T,m^T)$ are $\mathcal{H}_T$-measurable.
  \end{itemize}
\end{enumerate}
\end{definition}

\begin{proof}[Proof of Theorem~\ref{thm:fresh-node}]
Let $a=A_T\in[K]$ be the final chosen arm and $n=N_{a,T}\in\{1,\dots,T\}$ its final local count, both of which are $\mathcal{H}_T^-$-measurable. Write $2^{v_2(n)}$ for the largest power of two dividing $n$. In the left-to-right binary decomposition of $[1,n]$, the rightmost interval of $\mathcal{C}(n)$ is
\[
  I(n) \coloneqq \bigl[n - 2^{v_2(n)} + 1,\, n\bigr] \in \mathcal{T}_h,
\]
whereas every remaining interval $I\in\mathcal{C}(n)\setminus\{I(n)\}$ has right endpoint $\max I \le n-2^{v_2(n)} \le n-1 = N_{a,T-1}$. (When $n$ is even, $2^{v_2(n)}\ge 2$ and the leaf $[n,n]$ is merged into $I(n)$ rather than appearing in $\mathcal{C}(n)$.) Because $\max I(n)=n>N_{a,T-1}$ and the policy is completed-node causal, on each partition cell $\{A_T=a_0,\,N_{a_0,T}=n_0\}$ ($a_0\in[K]$, $1\le n_0\le T$), the trace of each event in $\mathcal{H}_T^-$ is determined by the reward table, the algorithmic sampling seeds, and $\{\zeta_{a',I} : (a',I)\ne(a_0,I(n_0))\}$. By mutual independence of the forest noises, partitioning over $(a_0,n_0)$ shows that conditional on $\mathcal{H}_T^-$, the random variable $\zeta_{a,I(n)}$ has exact law $\Lap(b_T)$.
Indeed, simulate with that one noise fixed to zero until the $n_0$-th pull of $a_0$ or the end of the horizon. No earlier decision can use the replaced value. The cell occurs precisely when this pull first takes the count to $n_0$ at time $T$, and the simulation then agrees on the entire pre-revelation history.
Check the total number of nodes in the forest: for $T=1$ we have $h_1=1$ and $2^{h_1}-1=1<4$, while for $T\ge 2$ setting $d=\lceil\log_2 T\rceil\ge 1$ gives $2^{d-1}\le T-1$ and $2^{h_T}-1 = 4\cdot 2^{d-1}-1 \le 4T-5 < 4T$. Thus $\abs{[K]\times\mathcal{T}_{h_T}} = K(2^{h_T}-1) < 4KT$ for all $T\ge 1$. Consider the $\mathcal{H}_T^-$-measurable event, with $B_T = b_T\log(8KT)$,
\[
  E_T^- \coloneqq \bigl\{\forall a'\in[K],\ \forall I\in\mathcal{T}_{h_T}\text{ with }\max I\le N_{a',T-1},\ \abs{\zeta_{a',I}} \le B_T\bigr\}.
\]
Since $(E_T^-)^c \subseteq \bigcup_{(a',I)\in[K]\times\mathcal{T}_{h_T}}\{\abs{\zeta_{a',I}}>B_T\}$ and $\PP(\abs{\zeta_{a',I}}>B_T)=e^{-B_T/b_T}=(8KT)^{-1}$, a union bound gives $\PP_\mu((E_T^-)^c) < 4KT/(8KT) = 1/2$, so $\PP_\mu(E_T^-) > 1/2$. On $E_T^-$, the sum $Z_a^{\mathrm{old}}\coloneqq\sum_{I\in\mathcal{C}(n)\setminus\{I(n)\}}\zeta_{a,I}$ has at most $h_T-1$ summands, each in $[-B_T,B_T]$, so $\abs{Z_a^{\mathrm{old}}}\le h_T B_T$.

Define the adverse fresh-noise event $G_T\in\mathcal{H}_T$ by
\begin{align*}
  G_T &\coloneqq E_T^- \cap
  \Bigl(\bigl\{A_T=i,\ \zeta_{i,I(n)} \le -(T+h_T B_T)\bigr\}\\
  &\qquad\qquad \cup \bigl\{A_T\ne i,\ \zeta_{a,I(n)} \ge T+h_T B_T\bigr\}\Bigr).
\end{align*}
Conditional on $\mathcal{H}_T^-$, on $E_T^-$ the one-sided $\Lap(b_T)$ tail gives $\PP_\mu(G_T\mid\mathcal{H}_T^-)=\frac12\exp(-(T+h_T B_T)/b_T)$, whence $\PP_\mu(G_T)=\E_\mu[\mathbf{1}_{E_T^-}\PP_\mu(G_T\mid\mathcal{H}_T^-)] \ge \frac14\exp(-(T+h_T B_T)/b_T)$.

On $G_T$, we bound $T J_i(N_T/T,m^T)$ in both cases using $0\le S_a(n)\le n\le T$:
\begin{itemize}
  \item If $A_T=i$, then $S_i(n)+Z_i(n) = S_i(n)+Z_i^{\mathrm{old}}+\zeta_{i,I(n)} \le T+h_T B_T-(T+h_T B_T)=0$, so $[S_i(n)+Z_i(n)]_0^n=0$ and $m_i^T=1/(n+2)$. Choosing any rival $j\ne i$ and testing $x=0\le y=m_j^T$ in~\eqref{eq:J-def} yields, by~\eqref{eq:d-sandwich},
  \[
    T J_i(N_T/T,m^T) \le n d(0,m_i^T) + N_{j,T} d(m_j^T,m_j^T) \le \frac{n\eps}{n+2} \le \eps.
  \]
  \item If $A_T=a\ne i$, then $S_a(n)+Z_a(n) \ge 0 - h_T B_T + (T+h_T B_T) = T \ge n$, so $[S_a(n)+Z_a(n)]_0^n=n$ and $m_a^T=(n+1)/(n+2)=1-1/(n+2)$. Testing rival $j=a$ at $x=m_i^T\le y=1$ in~\eqref{eq:J-def} yields
  \[
    T J_i(N_T/T,m^T) \le N_{i,T} d(m_i^T,m_i^T) + n d(1,m_a^T) \le \frac{n\eps}{n+2} \le \eps.
  \]
\end{itemize}
Applying Proposition~\ref{prop:pair} on $G_T$ gives $R_T \ge (2T^2)^{-1}e^{-\eps}e^{-\eps} = (2T^2)^{-1}e^{-2\eps}$, so $p_T(\mu)=\E_\mu[R_T]\ge (2T^2)^{-1}e^{-2\eps}\PP_\mu(G_T)$, proving~\eqref{eq:fresh-floor} and the zero speed-$T$ limit.
\end{proof}

Before analyzing deterministic and adaptive pull proportions, we record the moment generating bound for deterministic prefix noise sums.

\begin{lemma}[Prefix absolute-noise moment bound]\label{lem:prefix-mgf}
For any fixed deterministic count $0\le n\le T$, any arm $a\in[K]$, and any $\eta\in(0,1)$,
\begin{equation}\label{eq:prefix-mgf}
  \E\left[\exp\left(\frac{1-\eta}{b_T}\sum_{I\in\mathcal{C}(n)}\abs{\zeta_{a,I}}\right)\right]
  \le \eta^{-h_T},
\end{equation}
and for two distinct arms $a\ne a'$ and deterministic counts $n_a,n_{a'}$, the joint sum has moment generating function at $(1-\eta)/b_T$ bounded by $\eta^{-2h_T}$.
\end{lemma}
\begin{proof}
For $\zeta\sim\Lap(b_T)$, $\abs{\zeta}/b_T$ is standard exponential, so $\E[\exp((1-\eta)\abs{\zeta}/b_T)] = \eta^{-1}$ for $\eta\in(0,1)$. Because $\mathcal{C}(n)$ consists of $\abs{\mathcal{C}(n)}\le h_T$ distinct deterministic nodes of arm $a$ (and arm trees are mutually independent), multiplying the independent factors and using $\eta^{-1}>1$ proves both claims.
\end{proof}

Conditioning on random adaptive terminal counts need not preserve~\eqref{eq:prefix-mgf}: stopping pulls of an arm when its observed prefix estimate is favorable biases the conditional law of its covering noises. By contrast, when the terminal count vector $N_T=n^{(T)}$ is deterministic (even if the intermediate interleaving of pulls across arms is chosen causally), at horizon $T$ the terminal totals $S_a(n_a^{(T)})$ and $Z_a(n_a^{(T)})$ sum over the fixed index sets $\{1,\dots,n_a^{(T)}\}$ and $\mathcal{C}(n_a^{(T)})$, and therefore have a joint law independent of the interleaving.

\begin{proof}[Proof of Proposition~\ref{prop:det-slower}]
Put $n=n^{(T)}$. Suppose first that $w_a=0$ for some arm $a$ attaining $C(w,\mu)=0$ (either $a=i$ or some rival $a=j\ne i$), so $n_a=o(T)$. If $n_a=0$ along a subsequence of horizons, then Corollary~\ref{cor:game-props}(2)--(3) gives $J_i(n/T,m^T)=0$, so Proposition~\ref{prop:pair} yields $p_T(\mu)\ge (2T^2)^{-1}e^{-\eps}$ and $-(b_T/T)\log p_T(\mu)\to 0$. If $n_a\ge 1$, pick one fixed interval $I_0\in\mathcal{C}(n_a)$. With probability at least $1/2$ all other forest noises have absolute value at most $B_T=b_T\log(8KT)$, and independently requiring $\zeta_{i,I_0}\le -(n_i+h_T B_T)$ (for $a=i$) or $\zeta_{a,I_0}\ge n_a+h_T B_T$ (for $a\ne i$) occurs with probability $\frac12 e^{-(n_a+h_T B_T)/b_T}$ and forces $T J_i(n/T,m^T)\le\eps$ as in Theorem~\ref{thm:fresh-node}. Consequently,
\[
  0 \le -\frac{b_T}{T}\log p_T(\mu) \le \frac{n_a}{T} + O\left(\frac{b_T(\log T)^2}{T}\right) \longrightarrow 0 = C(w,\mu).
\]

Assume now that $C(w,\mu)>0$, which implies $\min(w_i,w_j)>0$ for every rival $j\ne i$, i.e., $w\in\operatorname{int}(\Delta_K)$. Fix $0<\delta<\frac14\min_{j\ne i}\Delta_j$ small enough that $\mu_j-4\delta>0$ and $\mu_i+4\delta<1$ for every $j\ne i$. Let $T$ be large enough that $n_a\ge \frac12 w_a T\ge 2/\delta$ for all $a\in[K]$.

For the lower bound on $-(b_T/T)\log p_T(\mu)$, Hoeffding's inequality implies that $\max_{a\in[K]}\abs{S_a(n_a)/n_a-\mu_a}\le\delta$ outside an event $E_{\mathrm{raw}}$ of probability at most $2K\exp(-T\delta^2\min_a w_a)$. When $E_{\mathrm{raw}}^c$ holds and simultaneously $m_i^T-m_j^T\ge\delta$ for every $j\ne i$, Corollary~\ref{cor:game-props}(2) gives $J_i(n/T,m^T)\ge c_\delta>0$ uniformly in $T$, so~\eqref{eq:bounds} gives $R_T\le (K-1)T^2 e^{\eps-c_\delta T}$. Otherwise, on $E_{\mathrm{raw}}^c$ there exists a rival $j\ne i$ with $m_i^T-m_j^T<\delta$. Because clipping $[u]_0^{n_a}$ is $1$-Lipschitz and fixes $S_a(n_a)\in[0,n_a]$, we have
\[
  \left|m_a(n_a) - \frac{S_a(n_a)}{n_a}\right|
  \le \frac{\abs{Z_a(n_a)} + 1}{n_a},
\]
so $m_i^T-m_j^T<\delta$ and $\abs{S_a(n_a)/n_a-\mu_a}\le\delta$ ($a\in\{i,j\}$) force
\begin{align*}
  \frac{\abs{Z_i(n_i)}}{n_i} + \frac{\abs{Z_j(n_j)}}{n_j}
  &\ge \Delta_j - 3\delta - \frac{1}{n_i} - \frac{1}{n_j},\\
  \abs{Z_i(n_i)} + \abs{Z_j(n_j)} &\ge \min(n_i,n_j)(\Delta_j - 3\delta) - 2.
\end{align*}
For any $\eta\in(0,1)$, Markov's inequality and Lemma~\ref{lem:prefix-mgf} bound the probability of this event by $\eta^{-2h_T}\exp(-(1-\eta)[\min(n_i,n_j)(\Delta_j-3\delta)-2]/b_T)$. Summing over $j\ne i$, noting that $e^{-\Omega_\delta(T)} = o(e^{-C(w,\mu)T/b_T})$ because $b_T\to\infty$, taking $-(b_T/T)\log$, and sending $T\to\infty$ followed by $\eta,\delta\downarrow 0$ yields $\liminf_{T\to\infty}-(b_T/T)\log p_T(\mu)\ge C(w,\mu)$.

For the reverse inequality, choose a rival $j\ne i$ attaining $C(w,\mu)$ and let $a\in\{i,j\}$ satisfy $\lim_{T\to\infty} n_a/T = \min(w_i,w_j)>0$. Pick one deterministic covering interval $I_0\in\mathcal{C}(n_a)$. The remaining noise sums $(Z_i(n_i)-\mathbf{1}\{a=i\}\zeta_{i,I_0})/n_i$ and $(Z_j(n_j)-\mathbf{1}\{a=j\}\zeta_{j,I_0})/n_j$ have variance $O(h_T b_T^2/T^2)\to 0$, so both they and the raw averages $S_i(n_i)/n_i-\mu_i$, $S_j(n_j)/n_j-\mu_j$ lie in $[-\delta/4,\delta/4]$ with probability tending to $1$. Independently of these variables, require $\zeta_{i,I_0}\le -n_i(\Delta_j+4\delta)$ if $a=i$, or $\zeta_{j,I_0}\ge n_j(\Delta_j+4\delta)$ if $a=j$, which has probability $\frac12\exp(-n_a(\Delta_j+4\delta)/b_T)$. On this intersection, each raw error plus residual noise per pull is at most $\delta/2$ in absolute value. Clipping is monotone and smoothing shifts a clipped average by at most $1/n_a\le\delta/2$ on either arm. Thus for $a=i$ we get $m_i^T\le\mu_j-3\delta<\mu_j-\delta\le m_j^T$, and for $a=j$ we get $m_j^T\ge\mu_i+3\delta>\mu_i+\delta\ge m_i^T$, since the comparison thresholds lie inside the unit interval. In both cases $m_j^T\ge m_i^T$, so $J_i(n/T,m^T)=0$ by Corollary~\ref{cor:game-props}(2) and $R_T\ge (2T^2)^{-1}e^{-\eps}$ by Proposition~\ref{prop:pair}. Taking $-(b_T/T)\log$ and letting $T\to\infty$ and $\delta\downarrow 0$ yields $\limsup_{T\to\infty}-(b_T/T)\log p_T(\mu)\le C(w,\mu)$.
\end{proof}

\section{Exact adaptive AO-Pri-BAI and the conditional limit}\label{sec:adaptive}

We now specify the exact sequential algorithm of~\cite[Algorithm~1]{ChenBianWuTan2026} (for smallest-index tie breaking, matching \texttt{forestRoundStepKernel} and \texttt{forestFinalKernel} in~\cite{GoogleDeepMind2026BAI}) and prove Theorem~\ref{thm:cond-limit} and Corollary~\ref{cor:adaptive-upper}.

\begin{definition}[Exact Bernoulli \textnormal{AO-Pri-BAI}]\label{def:aopri}
Fix $K\ge 2$, $\eps>0$, $\alpha\in(0,1)$, deterministic inverse temperatures $\beta_t>0$ ($t\ge 1$), and a deterministic tie-breaking rule on $[K]$ (for example, smallest index among maximizers). Given the reward table and Laplace forest of Definition~\ref{def:forest} at horizon $T\ge 1$, initialize $N_{a,0}=0$, $m_a^0=1/2$, cumulative loss $L_{0,a}=0$ for $a\in[K]$, and cumulative mixability gap $D_0=0$. For each round $t=1,\dots,T$:
\begin{enumerate}
  \item \emph{\textnormal{AdaHedge} allocation $\lambda_t\in\Delta_K$.} Set learning rate $\eta_t\coloneqq (\log K)/D_{t-1}$ if $D_{t-1}>0$, and $\eta_t\coloneqq\infty$ if $D_{t-1}=0$. When $\eta_t<\infty$, set $\lambda_{t,a}\coloneqq e^{-\eta_t L_{t-1,a}} / \sum_{b=1}^K e^{-\eta_t L_{t-1,b}}$; when $\eta_t=\infty$, let $\lambda_t$ be uniform on $\arg\min_{a\in[K]} L_{t-1,a}$.
  \item \emph{Empirical leader, challenger draw, and action draw.} Let $k_t\in\arg\max_{a\in[K]} m_a^{t-1}$ via the fixed tie-breaking rule. Let $\mathcal{F}_{t-1}$ be generated by the past decisions, observed rewards and all previously completed noises, with no future information. Conditional on this history, sample independently
  \begin{itemize}
    \item a challenger $z_t\in\Alt_{k_t}=\{z\in(0,1)^K : \max_{j\ne k_t} z_j > z_{k_t}\}$ from the Gibbs probability measure $q_t$ with Lebesgue density proportional to $\exp(-\beta_t F(\lambda_t,m^{t-1},z))$ on $\Alt_{k_t}$; and
    \item a pulled arm $A_t\in[K]$ from the mixed distribution $\hat{\lambda}_t \coloneqq (1-t^{-\alpha})\lambda_t + t^{-\alpha}\mathbf{1}/K$.
  \end{itemize}
  \item \emph{Tree and \textnormal{AdaHedge} updates.} Increment $N_{A_t,t}=N_{A_t,t-1}+1$ (keeping $N_{a,t}=N_{a,t-1}$ for $a\ne A_t$), observe $X_{A_t,N_{A_t,t}}$, update $m^t=(m_a(N_{a,t}))_{a\in[K]}$ via~\eqref{eq:est}, form the $[0,1]$-valued loss vector $\ell_{t,a}\coloneqq 1 - \eps^{-1} d(z_{t,a},m_a^{t-1})$ and $L_t\coloneqq L_{t-1}+\ell_t$, and update
  \begin{equation}\label{eq:adahedge-gap}
    g_t \coloneqq \lambda_t\cdot\ell_t - \bigl(M_{\eta_t}(L_t) - M_{\eta_t}(L_{t-1})\bigr),
    \qquad
    D_t \coloneqq D_{t-1} + g_t,
  \end{equation}
  where $M_\eta(L)\coloneqq -\eta^{-1}\log(K^{-1}\sum_{a=1}^K e^{-\eta L_a})$ for $0<\eta<\infty$ and $M_\infty(L)\coloneqq\min_{a\in[K]} L_a$.
\end{enumerate}
After round $T$, use fresh independent randomness to draw $\hat{\theta}_{T+1}\sim q_{\mathrm{Final}}(N_T,m^T)$ and output $\hat{a}_T\in\arg\max_{a\in[K]}\hat{\theta}_{T+1,a}$.
\end{definition}

\emph{Privacy of the exact transcript.} As in~\cite[Appendix~F]{ChenBianWuTan2026}, pad unused leaves beyond $T$ by zero and imagine releasing all noisy dyadic sums on the fixed reward table. Changing one cell shifts one sum on each of $h_T$ levels by at most one. The joint density ratio of these releases is at most $\exp(h_T/b_T)=e^\eps$. All decisions in Definition~\ref{def:aopri} can be simulated from those sums and independent seeds. Indeed the estimates query only completed intervals, the loss uses the previous estimates, and the exploration weights are data-independent. Post-processing therefore gives pure $\eps$-privacy in Definition~\ref{def:dp-policy} throughout the stated range. The broader class of Theorem~\ref{thm:fresh-node} can use raw rewards and need not be private.

\begin{lemma}[\textnormal{AdaHedge} oscillation, potential growth, and regret~{\cite[Lemmas~2--3]{deRooijVanErvenGrunwaldKoolen2014}}]\label{lem:adahedge}
Along every trajectory of Definition~\ref{def:aopri} with losses $\ell_t\in[0,1]^K$:
\begin{enumerate}
  \item On every reachable state with $D_{t-1}=0$, all coordinates of $L_{t-1}$ are equal, so $M_\infty(L_t)-M_\infty(L_{t-1}) = \min_{a\in\arg\min_b L_{t-1,b}} \ell_{t,a}$.
  \item At every round $t\ge 1$,
  \begin{equation}\label{eq:mixgap-bounds}
    0 \le g_t \le \max_{a\in[K]}\ell_{t,a} - \min_{a\in[K]}\ell_{t,a} \le 1,
    \qquad
    D_t^2 - D_{t-1}^2 \le 1 + \frac{\log K}{4},
  \end{equation}
  and when $\eta_t<\infty$, $g_t = \eta_t^{-1}\log(\sum_{a=1}^K \lambda_{t,a} e^{-\eta_t(\ell_{t,a}-\lambda_t\cdot\ell_t)}) \le \eta_t/8$.
  \item For every horizon $T\ge 1$ and every design $v\in\Delta_K$,
  \begin{equation}\label{eq:regret}
    \sum_{t=1}^T F(\lambda_t,m^{t-1},z_t)
    \ge \sum_{t=1}^T F(v,m^{t-1},z_t) - 2\eps D_T.
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), $L_0=0$ has equal coordinates; inductively, if $D_{t-1}=0$ and $L_{t-1}=c\,\mathbf{1}$, then $\lambda_t=\mathbf{1}/K$ and $g_t = K^{-1}\sum_a \ell_{t,a}-\min_a\ell_{t,a}$, which vanishes only when $\ell_t$ is constant, keeping $L_t$ constant whenever $D_t=0$. Thus $\arg\min_b L_{t-1,b}=[K]$ whenever $D_{t-1}=0$, and the two infinite-rate increment formulas agree on all reachable states.

For~(2), when $\eta_t=\infty$,~(1) gives $g_t=K^{-1}\sum_a\ell_{t,a}-\min_a\ell_{t,a}\in[0,\max_a\ell_{t,a}-\min_a\ell_{t,a}]$. When $\eta_t<\infty$, writing $\bar{\ell}_t=\lambda_t\cdot\ell_t$ gives the displayed centered exponential-moment formula for $g_t$; Jensen's inequality gives $g_t\ge 0$, bounding $-\eta_t\ell_{t,a}\le -\eta_t\min_b\ell_{t,b}$ gives $g_t\le\bar{\ell}_t-\min_b\ell_{t,b}\le\max_b\ell_{t,b}-\min_b\ell_{t,b}\le 1$, and Hoeffding's lemma for $[0,1]$-valued variables gives $g_t\le\eta_t/8$. Consequently $D_t^2-D_{t-1}^2 = 2 D_{t-1} g_t + g_t^2 \le \frac14\log K + 1$ when $D_{t-1}>0$ (and $g_t^2\le 1$ when $D_{t-1}=0$).

For~(3), $(\eta_t)_{t\ge 1}$ is nonincreasing in $(0,\infty]$, and $\eta\mapsto M_\eta(L)$ is nonincreasing on $(0,\infty]$ because $f(\eta)=\log(K^{-1}\sum_{a=1}^K e^{-\eta L_a})$ is convex on $[0,\infty)$ with $f(0)=0$, so $f(\eta)/\eta$ is nondecreasing and therefore $M_{\eta_t}(L_t)\le M_{\eta_{t+1}}(L_t)$ for $\eta_{t+1}\le\eta_t$. Telescoping~\eqref{eq:adahedge-gap} from $t=1$ to $T$ with $M_{\eta_1}(L_0)=0$ yields
\begin{align*}
  \sum_{t=1}^T \lambda_t\cdot\ell_t - D_T
  &= \sum_{t=1}^T \bigl(M_{\eta_t}(L_t)-M_{\eta_t}(L_{t-1})\bigr)
  \le M_{\eta_T}(L_T)\\
  &\le \min_{a\in[K]} L_{T,a} + \frac{\log K}{\eta_T}
  = \min_{a\in[K]} L_{T,a} + D_{T-1},
\end{align*}
using $K^{-1}\sum_a e^{-\eta L_a}\ge K^{-1}e^{-\eta\min_a L_a}$ (and $M_\infty(L_T)=\min_a L_{T,a}$ if $\eta_T=\infty$). Since $D_{T-1}\le D_T$ and $\ell_{t,a}=1-\eps^{-1}d(z_{t,a},m_a^{t-1})$, comparing $\min_a L_{T,a}\le\sum_{t=1}^T v\cdot\ell_t$ and multiplying by $-\eps$ proves~\eqref{eq:regret}.
\end{proof}

\begin{lemma}[History-uniform challenger excess concentration]\label{lem:challenger-tail}
At round $t\ge 1$, define the challenger excess $U_t \coloneqq F(\lambda_t,m^{t-1},z_t) - J_{k_t}(\lambda_t,m^{t-1})$. Then $0\le U_t\le\eps$, and for every $u>0$, writing $r\coloneqq\min\{1/2,\,u/(2\eps)\}$,
\begin{equation}\label{eq:challenger-tail}
  \PP\bigl(U_t > u \;\big|\; \mathcal{F}_{t-1}\bigr)
  \le 2 r^{-K} \exp\left(-\frac{\beta_t u}{2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Since $z_t\in\Alt_{k_t}$, $F(\lambda_t,m^{t-1},z_t)\ge J_{k_t}(\lambda_t,m^{t-1})\ge 0$ while $F\le\eps$, so $U_t\in[0,\eps]$. Choose a minimizing rival $j\ne k_t$ and a point $z^*\in H_j\coloneqq\{z\in[0,1]^K : z_j\ge z_{k_t}\}$ minimizing $F(\lambda_t,m^{t-1},z)$ on $H_j$, so $F(\lambda_t,m^{t-1},z^*)=J_{k_t}(\lambda_t,m^{t-1})$. Because $H_j$ is convex of Lebesgue volume $1/2$, the contracted set $H_{j,r}\coloneqq(1-r)z^*+r H_j\subseteq H_j$ has volume $r^K/2$, its interior lies in $\Alt_{k_t}$, and every $z\in H_{j,r}$ satisfies $\abs{z_a-z_a^*}\le r$ for all $a\in[K]$, whence Lemma~\ref{lem:cost}(3) bounds $F(\lambda_t,m^{t-1},z)$ by $J_{k_t}(\lambda_t,m^{t-1})+\eps r \le J_{k_t}(\lambda_t,m^{t-1})+u/2$. Thus the challenger normalizing integral on $\Alt_{k_t}$ is at least $\frac12 r^K \exp(-\beta_t[J_{k_t}(\lambda_t,m^{t-1})+u/2])$, whereas on $\{z\in\Alt_{k_t}:U_t>u\}$ the integrand is at most $\exp(-\beta_t[J_{k_t}(\lambda_t,m^{t-1})+u])$ over volume at most $1$. Taking the ratio proves~\eqref{eq:challenger-tail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cond-limit}]
Theorem~\ref{thm:fresh-node} already gives $-T^{-1}\log p_T(\mu)\to 0$ and the upper inequality $-\log p_T(\mu)\le C T/\log T$ in~\eqref{eq:rate-window}.

For the conditional limit and the lower inequality in~\eqref{eq:rate-window}, fix $s\in(0,1)$. Implement the round-$t$ exploration mixture $\hat{\lambda}_t=(1-t^{-\alpha})\lambda_t+t^{-\alpha}\mathbf{1}/K$ via an independent coin $E_t\sim\Ber(t^{-\alpha})$ that draws $A_t^{\mathrm{exp}}\sim\Unif([K])$ when $E_t=1$ and draws from $\lambda_t$ when $E_t=0$. Up to round $t_s\coloneqq\lfloor s T\rfloor-1$, for each arm $a\in[K]$ the forced uniform draws form a sum of independent Bernoulli indicators of total expectation $K^{-1}\sum_{t=1}^{t_s} t^{-\alpha} \ge 2 c_s T^{1-\alpha}$ (for a constant $c_s>0$ and large $T$), so the multiplicative Chernoff bound yields
\[
  \PP_\mu\bigl(\exists a\in[K],\ N_{a,t_s} < c_s T^{1-\alpha}\bigr)
  \le K \exp\bigl(-c'_s T^{1-\alpha}\bigr).
\]
Next, for any fixed $\delta>0$ and any deterministic local count $n\ge c_s T^{1-\alpha}$, nonexpansiveness of clipping around $n\mu_a\in[0,n]$ gives $\abs{m_a(n)-\mu_a}\le (\abs{S_a(n)-n\mu_a}+\abs{Z_a(n)}+1)/n$. For $T$ large enough that $1/n\le\delta/3$, Hoeffding's inequality and Lemma~\ref{lem:prefix-mgf} at $\eta=1/2$ yield
\begin{equation}\label{eq:det-prefix-dev}
\begin{aligned}
  \PP_\mu\bigl(\abs{m_a(n)-\mu_a}>\delta\bigr)
  &\le \PP_\mu\bigl(\abs{S_a(n)-n\mu_a}>\tfrac13 n\delta\bigr)
     + \PP_\mu\bigl(\abs{Z_a(n)}>\tfrac13 n\delta\bigr)\\
  &\le 2 e^{-2n\delta^2/9} + 2^{h_T} e^{-n\delta/(6 b_T)}.
\end{aligned}
\end{equation}
Taking a union bound over all $a\in[K]$ and all deterministic prefixes $\lceil c_s T^{1-\alpha}\rceil\le n\le T$ (at most $KT$ pairs) shows that
\[
  \PP_\mu\Bigl(\max_{\lfloor s T\rfloor\le t\le T+1}\ \norm{m^{t-1}-\mu}_\infty > \delta\Bigr)
  \le \exp\left(-\frac{c_{s,\delta}\, T^{1-\alpha}}{\log T}\right)
\]
for sufficiently large $T$, where $t=T+1$ denotes the terminal estimate $m^T$. Since $\alpha\in(0,1)$, this bound is summable over $T\ge 1$ for every fixed $s\in(0,1)\cap\mathbb{Q}$ and $\delta\in(0,1)\cap\mathbb{Q}$. Notice first that taking $s=1/2$ and $\delta=\frac14\min_{j\ne i}(\mu_i-\mu_j)$ gives an event of failure probability at most $\exp(-c_1 T^{1-\alpha}/\log T)$ on which $N_{a,T}\ge c_{1/2} T^{1-\alpha}$ for all $a$ and $m_i^T-m_j^T\ge\frac12(\mu_i-\mu_j)$ for all $j\ne i$; on that event Corollary~\ref{cor:game-props}(2) gives $T J_i(N_T/T,m^T)\ge c_2 T^{1-\alpha}$, so Proposition~\ref{prop:pair} yields $p_T(\mu)\le (K-1)T^2 e^{\eps-c_2 T^{1-\alpha}} + \exp(-c_1 T^{1-\alpha}/\log T)$, proving the lower inequality in~\eqref{eq:rate-window}.

Returning to any joint space coupling the horizon-$T$ runs, Borel--Cantelli implies on a single event of probability one (without requiring independence across horizons) that for every rational $s\in(0,1)$, $\max_{\lfloor s T\rfloor\le t\le T+1}\norm{m^{t-1}-\mu}_\infty\to 0$ as $T\to\infty$; in particular, for each fixed rational $s\in(0,1)$, $k_t=i$ holds for all $\lfloor s T\rfloor\le t\le T$ once $T$ is sufficiently large.

By Lemma~\ref{lem:challenger-tail} and $\beta_t\to\infty$, for every $u>0$, $\E[U_t\mid\mathcal{F}_{t-1}]\le u + 2\eps r^{-K} e^{-\beta_t u/2}$. The right side tends to $u$ uniformly over histories. Letting $u\downarrow0$ gives uniform convergence of the conditional mean to zero, so $T^{-1}\sum_{t=1}^T \E[U_t\mid\mathcal{F}_{t-1}]\to 0$ deterministically. Moreover, $(U_t-\E[U_t\mid\mathcal{F}_{t-1}])_{t=1}^T$ is a martingale difference sequence bounded in $[-\eps,\eps]$, so Azuma--Hoeffding gives $\PP_\mu(\abs{T^{-1}\sum_{t=1}^T(U_t-\E[U_t\mid\mathcal{F}_{t-1}])}>\gamma)\le 2 e^{-T\gamma^2/(2\eps^2)}$, which is summable over $T$ for every rational $\gamma>0$. Thus $T^{-1}\sum_{t=1}^T U_t\to 0$ almost surely. Applying Azuma--Hoeffding similarly to $(\mathbf{1}\{A_t=a\}-\hat{\lambda}_{t,a})_{t=1}^T$ for each $a\in[K]$ and using $T^{-1}\sum_{t=1}^T\norm{\hat{\lambda}_t-\lambda_t}_1\le 2 T^{-1}\sum_{t=1}^T t^{-\alpha}\to 0$ gives $\norm{N_T/T - \bar{\lambda}_T}_1\to 0$ almost surely, where $\bar{\lambda}_T\coloneqq T^{-1}\sum_{t=1}^T\lambda_t$.

Choose $w^*\in\arg\max_{w\in\Delta_K} J_i(w,\mu)$ in~\eqref{eq:regret} and note $D_T=O(\sqrt{T})$ by~\eqref{eq:mixgap-bounds}. On the suffix $t\in[\lfloor s T\rfloor,T]$ once $k_t=i$, we have $z_t\in\Alt_i$, so $F(w^*,m^{t-1},z_t)\ge J_i(w^*,m^{t-1})\ge\tau(\mu)-(e^\eps-1)\norm{m^{t-1}-\mu}_\infty$, while $F(\lambda_t,m^{t-1},z_t)=J_i(\lambda_t,m^{t-1})+U_t\le J_i(\lambda_t,\mu)+(e^\eps-1)\norm{m^{t-1}-\mu}_\infty+U_t$. Bounding the first $\lfloor s T\rfloor-1$ rounds by $\eps$, dividing~\eqref{eq:regret} by $T$, sending $T\to\infty$ and then rational $s\downarrow 0$, we obtain $\liminf_{T\to\infty} T^{-1}\sum_{t=1}^T J_i(\lambda_t,\mu)\ge\tau(\mu)$ almost surely. By concavity and $\eps$-Lipschitz continuity of $J_i(\cdot,\mu)$ (Corollary~\ref{cor:game-props}(1)),
\begin{align*}
  \tau(\mu) \ge J_i(N_T/T,\mu)
  &\ge J_i(\bar{\lambda}_T,\mu) - \eps\norm{N_T/T-\bar{\lambda}_T}_1\\
  &\ge \frac{1}{T}\sum_{t=1}^T J_i(\lambda_t,\mu) - \eps\norm{N_T/T-\bar{\lambda}_T}_1,
\end{align*}
so $J_i(N_T/T,\mu)\to\tau(\mu)$ almost surely. Since $m^T\to\mu$ almost surely, Proposition~\ref{prop:pair} proves $-T^{-1}\log R_T\to\tau(\mu)$ almost surely.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:adaptive-upper}]
Note first that $C(w,\mu)=\min_{j\ne i}\Delta_j\min(w_i,w_j)=\min_{a\in[K]} w_a d_a^*$ for every $w\in\Delta_K$; summing $w_a\ge C(w,\mu)/d_a^*$ over $a\in[K]$ gives the second inequality in~\eqref{eq:adaptive-ceiling}.

For the first inequality, put $C^*\coloneqq\max\{C(w,\mu):w\in\Delta_K,\ J_i(w,\mu)=\tau(\mu)\}>0$ (positive by Corollary~\ref{cor:game-props}(3)) and fix $\delta>0$ small enough that $\mu_j-4\delta>0$ and $\mu_i+4\delta<1$ for all $j\ne i$. Let $v_{T-1}\coloneqq N_{T-1}/(T-1)$ be the empirical pull fractions \emph{before} the final choice $A_T$. Since $\norm{N_T/T-v_{T-1}}_1=O(1/T)$, Theorem~\ref{thm:cond-limit} and Proposition~\ref{prop:pair} imply that $\PP_\mu(C(v_{T-1},\mu)\le C^*+\delta)\to 1$ and $\PP_\mu(\min_a v_{T-1,a}\ge w_{\min}/2)\to 1$ for $w_{\min}\coloneqq\min\{w_a^*:J_i(w^*,\mu)=\tau(\mu),\,a\in[K]\}>0$. Likewise, by the union bounds in the proof of Theorem~\ref{thm:cond-limit}, with probability tending to $1$ all pre-round-$T$ raw averages satisfy $\abs{S_a(N_{a,T-1})/N_{a,T-1}-\mu_a}\le\delta$ and all pre-round-$T$ completed noises satisfy $\abs{\zeta_{a',I}}\le B_T'=b_T\log(8KT^2)$. The latter failure probability is at most $4KT/(8KT^2)=1/(2T)$, by a union over the full forest. Let $\mathcal{E}_{T-1}\in\mathcal{F}_{T-1}$ be the intersection of these pre-round-$T$ events, so $\PP_\mu(\mathcal{E}_{T-1})\to 1$.

On $\mathcal{E}_{T-1}$, select $a_*\in\arg\min_{a\in[K]} v_{T-1,a} d_a^*$ deterministically, together with a rival pair $(i,j_*)$ realizing $v_{T-1,a_*} d_{a_*}^*=C(v_{T-1},\mu)$ ($a_*\in\{i,j_*\}$). Conditional on $\mathcal{F}_{T-1}$, forced exploration gives $\PP_\mu(A_T=a_*\mid\mathcal{F}_{T-1})\ge T^{-\alpha}/K$. On $\mathcal{E}_{T-1}\cap\{A_T=a_*\}\in\mathcal{H}_T^-$, put $n=N_{a_*,T}=N_{a_*,T-1}+1$; the last reward shifts $S_{a_*}(n)/n$ by $O(1/T)$, and the previously completed covering noises of $a_*$ contribute at most $h_T B_T'/n = O((\log T)^3/T)$. The same order holds for the normalized noise on the untouched arm. Including smoothing and the last reward, these additional errors are less than $\delta/2$ per arm for large $T$. Conditional on $\mathcal{H}_T^-$, the fresh covering noise $\zeta_{a_*,I(n)}\sim\Lap(b_T)$ reverses the ordering to give $m_i^T\le m_{j_*}^T$ (giving $J_i(N_T/T,m^T)=0$) whenever $\zeta_{i,I(n)}\le -n(d_i^*+4\delta)$ (if $a_*=i$) or $\zeta_{j_*,I(n)}\ge n(d_{j_*}^*+4\delta)$ (if $a_*=j_*$), an event of conditional probability $\frac12\exp(-n(d_{a_*}^*+4\delta)/b_T)$. Since $n d_{a_*}^*/T = C(v_{T-1},\mu)+O(1/T)\le C^*+\delta+O(1/T)$ and $T^{-\alpha}/K$ contributes $o(T/b_T)$ in the logarithm, Proposition~\ref{prop:pair} gives $\limsup_{T\to\infty}-(b_T/T)\log p_T(\mu)\le C^*+\delta+4\delta$. Sending $\delta\downarrow 0$ completes the proof.
\end{proof}

\section{Vanishing slower-scale exponents under adaptive sampling}\label{sec:slower-zero}

We now prove Theorem~\ref{thm:adaptive-slower-zero}, handling fast polynomial schedules ($\rho>1/2$) in Section~\ref{subsec:fast-poly} and repeated suboptimal means under one-sided polynomial lower bounds ($\rho>0$) in Section~\ref{subsec:repeated-subopt}.

\subsection{Dyadic subtree resets under fast polynomial schedules}\label{subsec:fast-poly}
\begin{proof}[Proof of Theorem~\ref{thm:adaptive-slower-zero}\textnormal{(1)}]
Assume $c_\beta t^\rho \le \beta_t \le C_\beta t^\rho$ for $t\ge t_*$ with $\rho>1/2$; adjusting $c_\beta,C_\beta$ over $1\le t<t_*$ (where $\beta_t>0$), we may assume $c_\beta t^\rho\le\beta_t\le C_\beta t^\rho$ for all $t\ge 1$. Because $\rho>1/2$, we have $(1-\rho)_+(\rho+1/2) < 1/2$, so the open interval $\bigl(2(1-\rho)_+,\,(\rho+1/2)^{-1}\bigr)\subseteq(0,1)$ is nonempty. Fix $\xi$ in this interval. For large $T$, set $m=\lfloor\xi\log_2 T\rfloor$, so $q\coloneqq 2^m$ is a power of two satisfying $\frac12 T^\xi < q \le T^\xi$, and put $s\coloneqq K q = o(T)$. Fix any arm $c\in[K]$ and write $\theta\coloneqq\mu_c\in(0,1)$. We first construct the path with bias parameter $r\coloneqq\lceil\sqrt{q}(\log\log T)^2\rceil = o(q)$ to make the mechanism transparent, and then record the polynomial saving obtained at $r=\lceil\kappa\sqrt{q}\log T\rceil$.

Expose the independent reward table $(X_{a,n})$ and Laplace forest $(\zeta_{a,I})$ first; conditional on these arrays, the sequential round kernels still sample $(z_t,A_t)$ from independent random seeds without post-hoc conditioning on a completed schedule.

\emph{Step 1: Forest and reward-table event $\mathcal{E}_{\mathrm{arr}}$.} Constrain the base arrays by imposing the following conditions. Conditional on the reward table the three noise restrictions concern disjoint node sets.
\begin{enumerate}
  \item[(a)] For every node $I\in\mathcal{T}_{h_T}$ with right endpoint $\max I < q$, require $\zeta_{c,I}\ge\abs{I}$ on arm $c$ and $\zeta_{a,I}\le-\abs{I}$ on every arm $a\ne c$. Within the $[1,q]$ subtree ($q=2^m$), at each level $0\le\ell\le m-1$ exactly $2^{m-\ell}-1$ nodes have right endpoint strictly below $q$, giving $2q-m-2$ constrained nodes per arm of total length $\sum_{\ell=0}^{m-1}(q-2^\ell)=m q-(q-1)\le q h_T$. By independence, the negative log probability across all $K$ arms is at most $K(2q\log 2 + q h_T/b_T) = K(2\log 2+\eps)q = O(q)$. Under this condition, for every $1\le n<q$, every interval $I\in\mathcal{C}(n)$ satisfies $\max I\le n<q$, so $Z_c(n)\ge n$ and $Z_a(n)\le -n$ ($a\ne c$), forcing
  \begin{equation}\label{eq:extreme-est}
    m_c(n) = 1 - \frac{1}{n+2},
    \qquad
    m_a(n) = \frac{1}{n+2} \quad (a\ne c),
    \qquad 1\le n < q.
  \end{equation}
  \item[(b)] On the reward table, require $\abs{S_a(n)-n\mu_a}\le\sqrt{2n\log(4KT)}$ for all $a\in[K]$ and $q\le n\le T$ (failure probability at most $2KT(4KT)^{-4}=o(1)$ by Hoeffding's inequality). For each $a\ne c$, conditional on $S_a(q)$, require the independent subtree-root noise $\zeta_{a,[1,q]}$ to lie within $T^{-3}$ of $\zeta_{a,[1,q]}^*\coloneqq(q+2)\theta-1-S_a(q)$. Since $\abs{\zeta_{a,[1,q]}^*}\le q+1$, this interval of width $2T^{-3}$ has conditional $\Lap(b_T)$ probability at least $(b_T T^3)^{-1}e^{-(q+2)/b_T}$, costing $O(q/b_T+\log T)$ in negative log probability across all $a\ne c$. Because $\mathcal{C}(q)=\{[1,q]\}$ drops every node of right endpoint below $q$ and $(q+2)\theta-1\in[1,q-1]$ for large $T$, clipping is inactive at count $q$ and $m_a(q)=\theta+O(T^{-3})$ for all $a\ne c$.
  \item[(c)] On arm $c$, require $\abs{\zeta_{c,I}}\le B_T=b_T\log(8KT)$ for every node $I\in\mathcal{T}_{h_T}$ with $\max I\ge q$; these nodes are disjoint from~(a) and fail with probability less than $1/2$. For every $n\ge q$, the first interval of $\mathcal{C}(n)$ has length $2^{\lfloor\log_2 n\rfloor}\ge q$, so every interval in $\mathcal{C}(n)$ has right endpoint at least $q$. Combining~(b) and~(c) yields, for all $q\le n\le T$,
  \begin{equation}\label{eq:post-reset-err}
  \begin{aligned}
    \abs{m_c(n)-\theta}
    &\le C_1\left(\sqrt{\frac{\log T}{n}} + \frac{h_T b_T\log T + 1}{n}\right),\\
    \sum_{n=q}^T \abs{m_c(n)-\theta}^2 &= O\bigl((\log T)^4\bigr).
  \end{aligned}
  \end{equation}
\end{enumerate}
For large $T$, $-\log\PP_\mu(\mathcal{E}_{\mathrm{arr}}) = O(q + \log T)$.

\emph{Step 2: Building $D_{t_1}\asymp\sqrt{q}$ at bounded loss spread.} Put $t_1\coloneqq K(q-1)-r$. Through round $s=Kq$, prescribe the deterministic round-robin action sequence $(c,a_2,\dots,a_K,c,a_2,\dots,a_K,\dots)$ cycling through $[K]$ starting at $c$. By forced exploration, each prescribed action $A_t$ has conditional probability at least $t^{-\alpha}/K$, so all $s$ prescribed pulls together cost at most $s\log(K s^\alpha)=O(q\log T)$ in negative log probability.

At round $t=1$, $m^0=(\frac12,\dots,\frac12)$, $\lambda_1=\mathbf{1}/K$, and tie-breaking picks some initial leader $k_1\in[K]$. Choose a rival $j_1\ne k_1$ and require $z_1$ in the asymmetric open box $\mathcal{B}_1=\{z\in(0,1)^K : z_{j_1}\in(3/4,7/8),\ z_a\in(7/16,9/16)\text{ for }a\ne j_1\}\subseteq\Alt_{k_1}$. This box has volume $8^{-K}$ and conditional probability at least $8^{-K}e^{-\eps\beta_1}$ (constant cost $O(1)$). Because $u\mapsto d(u,1/2)$ has derivative $\min\{\eps,\logit u\}>0$ on $(1/2,1)$ and is symmetric about $1/2$, every $z\in\mathcal{B}_1$ satisfies $d(z_{j_1},1/2)-d(z_{k_1},1/2)\ge\frac{3}{16}\min\{\eps,\log(9/7)\}$, giving
\begin{align*}
  D_1 = g_1 &= \frac{1}{K}\sum_{a=1}^K \ell_{1,a} - \min_{a\in[K]}\ell_{1,a}
  \ge \frac{1}{K}(\ell_{1,k_1}-\ell_{1,j_1})\\
  &\ge d_0 \coloneqq \frac{3}{16 K\eps}\min\bigl\{\eps,\log(9/7)\bigr\} > 0.
\end{align*}
Leave the challengers $z_2,\dots,z_K$ in the remainder of the first round-robin cycle unrestricted. At the end of round $K$, every arm has local count $1$, $d_0\le D_K\le K$, and the loss spread $\Delta L_K\coloneqq\max_a L_{K,a}-\min_a L_{K,a}$ is at most $K$.

For every round $t\in\{K+1,\dots,K(q-1)\}$, every arm $a\in[K]$ has local count $n_a^{t-1}\in\{1,\dots,q-1\}$ with $n_a^{t-1}\ge\lfloor(t-1)/K\rfloor\ge t/(2K)$, so~\eqref{eq:extreme-est} holds and $c$ is the unique empirical leader ($m_c^{t-1}\ge 2/3 > 1/3 \ge m_j^{t-1}$ for $j\ne c$), giving $k_t=c$. For $t\in\{K+1,\dots,t_1\}$, choose $a_t\in\arg\max_{a\in[K]} L_{t-1,a}$ (smallest index on ties), so $\lambda_{t,a_t}=\lambda_{\min,t}\coloneqq\min_{a\in[K]}\lambda_{t,a}$. With $\omega_T\coloneqq T^{-3}$, define the open box $\mathcal{B}_t=\prod_{a=1}^K I_{t,a}\subseteq(0,1)^K$ of volume $T^{-3K}$ by setting $I_{t,c}=(0,\omega_T)$ and $I_{t,j}=(m_j^{t-1},m_j^{t-1}+\omega_T)$ ($j\ne c$) when $a_t=c$, and setting $I_{t,a_t}=(1-\omega_T,1)$, $I_{t,c}=(m_c^{t-1}-\omega_T,m_c^{t-1})$, and $I_{t,j}=(m_j^{t-1},m_j^{t-1}+\omega_T)$ ($j\notin\{c,a_t\}$) when $a_t\ne c$. Since $1/(q+1)>T^{-3}$ for large $T$, we have $\mathcal{B}_t\subseteq\Alt_c$. On $\mathcal{B}_t$, coordinate $a_t$ contributes at most $\eps\lambda_{t,a_t}=\eps\lambda_{\min,t}$ and all other coordinates lie within $T^{-3}$ of their estimates, so $F(\lambda_t,m^{t-1},z)\le\eps\lambda_{\min,t}+\eps T^{-3}$. Conversely, applying~\eqref{eq:dual} at $s=-\eps$ for arm $c$ and $s=+\eps$ for $j\ne c$ with~\eqref{eq:extreme-est} gives $d(z_c,m_c^{t-1})\ge\eps(1-z_c)-C_2/t$ and $d(z_j,m_j^{t-1})\ge\eps z_j-C_2/t$ for all $z\in[0,1]^K$. Every $z\in\Alt_c$ admits some $j\ne c$ with $z_j>z_c$, so using $d\ge 0$ first gives
\begin{align*}
  F(\lambda_t,m^{t-1},z) &\ge \lambda_{\min,t}\bigl(d(z_c,m_c^{t-1})+d(z_j,m_j^{t-1})\bigr)\\
  &\ge \eps\lambda_{\min,t}(1-z_c+z_j) - \frac{2 C_2}{t}
  > \eps\lambda_{\min,t} - \frac{2 C_2}{t}.
\end{align*}
Bounding the challenger partition function on $\Alt_c$ above by $\exp(-\beta_t\eps\lambda_{\min,t}+2 C_2\beta_t/t)$ cancels $\exp(-\beta_t\eps\lambda_{\min,t})$, leaving
\[
  \PP(z_t\in\mathcal{B}_t\mid\mathcal{F}_{t-1})
  \ge T^{-3K}\exp\left(-\frac{2 C_2\beta_t}{t}-\eps\beta_t T^{-3}\right).
\]
Summing over $K+1\le t\le t_1\le Kq$ costs $O(q\log T + \sum_{t=1}^{Kq} t^{\rho-1}) = O(q\log T + q^\rho)$ in negative log probability.

On $\mathcal{B}_t$, we have $0\le\ell_{t,a_t}\le C_3/t$ and $1-T^{-3}\le\ell_{t,b}\le 1$ for $b\ne a_t$. Since $L_{t-1,a_t}=\max_a L_{t-1,a}$, at each step $\max_a L_{t,a}\le\max_a L_{t-1,a}+1$ while $\min_a L_{t,a}\ge\min\{\min_a L_{t-1,a}+1-T^{-3},\,\max_a L_{t-1,a}\}$, yielding $\Delta L_t\le\max\{\Delta L_{t-1}+T^{-3},1\}$ and hence $\Delta L_t\le K+Kq T^{-3}\le K+1$ for all $K\le t\le t_1$. Since $D_{t-1}\ge D_1\ge d_0$, we have $\eta_t\le\eta_{\max}\coloneqq(\log K)/d_0$, so $\lambda_{t,a}\ge K^{-1}e^{-\eta_{\max}(K+1)}=:\lambda_*>0$ for all $a\in[K]$. Once $t\ge 4 C_3$, $\ell_{t,a_t}\le 1/4$ and $\ell_{t,b}\ge 3/4$ ($b\ne a_t$), so $\operatorname{Var}_{\lambda_t}(\ell_t)\ge\frac18\lambda_*^2$. Using $e^x\ge 1+x+\frac12 e^{-\eta_{\max}}x^2$ for $\abs{x}\le\eta_{\max}$ in Lemma~\ref{lem:adahedge}(2) gives $g_t\ge c_0\eta_t = (c_0\log K)/D_{t-1}$ for a constant $c_0>0$, whence $D_t^2-D_{t-1}^2\ge 2 c_0\log K>0$. Combined with~\eqref{eq:mixgap-bounds}, this yields $D_{t_1}\asymp\sqrt{q}$.

\emph{Step 3: Creating the loss bias and triggering the $[1,q]$ reset.} For the $r$ rounds $t=t_1+1,\dots,K(q-1)$, prescribe the arm-$c$ box $(0,\omega_T)_c\times\prod_{j\ne c}(m_j^{t-1},m_j^{t-1}+\omega_T)_j\subseteq\Alt_c$. Using the crude bounds $F\le\eps$ and partition function $\le 1$ gives conditional probability at least $T^{-3K}e^{-\eps\beta_t}$ per round, for a total negative log probability cost $O(r(\log T+q^\rho))$. Leave the challengers in the final $K$ round-robin rounds $t=K(q-1)+1,\dots,s=Kq$ unrestricted. At time $s$, every arm reaches exact count $N_{a,s}=q$ (resetting $m_a^s=\theta+O(T^{-3})$ for all $a\ne c$), $c_D\sqrt{q}\le D_s\le C_D\sqrt{q}$ for constants $0<c_D\le C_D<\infty$, and, since $\sum_{t=t_1+1}^{K(q-1)}(1/t+T^{-3})=O(r/q)=o(1)$, $L_{s,a}-L_{s,c}=r+O(1)$ for every $a\ne c$. Because $\xi(\rho+1/2)<1$, the cumulative negative log probability through round $s$ is
\[
  O\bigl(q\log T + q^\rho + q^{\rho+1/2}(\log\log T)^2\bigr) = o(T/b_T).
\]

\emph{Step 4: Maintaining the bias on $s<t\le T$.} For every round $t=s+1,\dots,T$, require $A_t=c$ and $U_t\le u_t\coloneqq C_4\log T/\beta_t$. Since $\beta_t\le C_\beta T^\rho$, in Lemma~\ref{lem:challenger-tail} we have $r_t^{-K}\le C_5 T^{K\rho}$ for large $T$, so choosing $C_4=2(K\rho+4)$ ensures $\PP(U_t>u_t\mid\mathcal{F}_{t-1})\le T^{-3}$ uniformly over $\mathcal{F}_{t-1}$.

Along any prefix of $s+1,\dots,T$ on which these events and $\mathcal{E}_{\mathrm{arr}}$ hold, $N_{a,t-1}=q$ for all $a\ne c$ and $N_{c,t-1}=q+t-1-s\ge q$, so $e_t\coloneqq\max_{a\in[K]}\abs{m_a^{t-1}-\theta}$ satisfies the sum of $e_t^2$ up to that point is $O((\log T)^4)$ by~\eqref{eq:post-reset-err} and Step~1(b), and $m_a^{t-1}$ stays inside a fixed compact subinterval of $(0,1)$ around $\theta$ where $d(u,v)\le\kl(u,v)\le C_0'(u-v)^2$. Let $a^*\in\arg\min_{a\in[K]}\lambda_{t,a}$, so $\lambda_{t,a^*}=\lambda_{\min,t}$. In $J_{k_t}(\lambda_t,m^{t-1})$, if $a^*=k_t$, choose any rival $j\ne k_t$ and test $x=y=m_j^{t-1}\le m_{k_t}^{t-1}$; if $a^*\ne k_t$, choose rival $j=a^*$ and test $x=y=m_{k_t}^{t-1}\ge m_{a^*}^{t-1}$. Either way only the $a^*$ coordinate is nonzero, yielding $J_{k_t}(\lambda_t,m^{t-1})\le C_0\lambda_{\min,t} e_t^2$. Since $\lambda_{\min,t}\sum_{a=1}^K d(z_{t,a},m_a^{t-1})\le F(\lambda_t,m^{t-1},z_t)=J_{k_t}(\lambda_t,m^{t-1})+U_t$, dividing by $\lambda_{\min,t}$ gives
\begin{equation}\label{eq:step-div-bound}
  \sum_{a=1}^K d(z_{t,a},m_a^{t-1}) \le C_0 e_t^2 + \frac{U_t}{\lambda_{\min,t}}.
\end{equation}

We verify inductively that $\Sigma_t\coloneqq\sum_{u=s+1}^t\sum_{a=1}^K d(z_{u,a},m_a^{u-1})\le\eps\sqrt{q}$ for all $s\le t\le T$. Suppose $\Sigma_{t-1}\le\eps\sqrt{q}$ for some $t\in\{s+1,\dots,T\}$ (true at $t=s+1$ with $\Sigma_s=0$). For each $s<u<t$, $1-\ell_{u,a}=\eps^{-1}d(z_{u,a},m_a^{u-1})\ge 0$, so by Lemma~\ref{lem:adahedge}(2), $0\le g_u\le\max_a\ell_{u,a}-\min_a\ell_{u,a}\le\eps^{-1}\sum_{a=1}^K d(z_{u,a},m_a^{u-1})$. Summing over $s<u<t$ shows that $c_D\sqrt{q}\le D_s\le D_{t-1}\le D_s+\sqrt{q}\le(C_D+1)\sqrt{q}$, while $\Delta L_{t-1}\le r+\sqrt{q}+O(1)\le 2r$ and $L_{t-1,a}-L_{t-1,c}\ge r-\sqrt{q}-O(1)\ge r/2$ for all $a\ne c$. Consequently, at round $t$ itself,
\begin{align*}
  \lambda_{\min,t} &\ge \frac{1}{K}\exp\left(-\frac{2r\log K}{c_D\sqrt{q}}\right)
  \ge \exp\bigl(-C_6(\log\log T)^2\bigr),\\
  1-\lambda_{t,c} &\le K\exp\bigl(-c_6(\log\log T)^2\bigr).
\end{align*}
Summing~\eqref{eq:step-div-bound} through round $t$ with $U_u\le C_4\log T/(c_\beta u^\rho)$ and $\sum_{u=1}^T u^{-\rho}\le C_7(\log T)T^{(1-\rho)_+}$ gives
\begin{align*}
  \Sigma_t &\le O\bigl((\log T)^4\bigr) + e^{C_6(\log\log T)^2} O\bigl((\log T)^2 T^{(1-\rho)_+}\bigr)\\
  &= T^{(1-\rho)_++o(1)} + O\bigl((\log T)^4\bigr) = o(\sqrt{q}) < \eps\sqrt{q}
\end{align*}
for large $T$, because $\xi/2>(1-\rho)_+$ and $\xi>0$. Thus $\Sigma_t\le\eps\sqrt{q}$ holds through $t=T$.

Because $(z_t,A_t)$ are conditionally independent given $\mathcal{F}_{t-1}$, multiplying $(1-T^{-3})[(1-t^{-\alpha})\lambda_{t,c}+t^{-\alpha}/K]$ across $s<t\le T$ adds negative log probability at most
\begin{align*}
  &O(T^{-2}) + O\left(T e^{-c_6(\log\log T)^2} + \sum_{t=s+1}^T t^{-\alpha}\right)\\
  &\qquad = O\bigl(T e^{-c_6(\log\log T)^2} + T^{1-\alpha}\bigr) = o(T/b_T).
\end{align*}
At horizon $T$, every arm $a\ne c$ has $N_{a,T}=q$. Whether $c=i$ (choose any rival $j\ne i$ with $N_{j,T}=q$ and test $x=m_i^T\le y=\max\{m_i^T,m_j^T\}$) or $c\ne i$ (so $N_{i,T}=q$; choose rival $j=c$ and test $x=\min\{m_i^T,m_c^T\}\le y=m_c^T$), we have $T J_i(N_T/T,m^T)\le\eps q$. Proposition~\ref{prop:pair} then yields $R_T\ge(2T^2)^{-1}e^{-\eps-\eps q}$ on the constructed event, and since $q\le T^\xi=o(T/b_T)$, we conclude $-\log p_T(\mu)=o(T/b_T)$, proving~\eqref{eq:slower-zero}.

Finally, replacing $r$ by $\lceil\kappa\sqrt{q}\log T\rceil$ with $c_D$ chosen uniformly for $r=o(q)$ (use the growth already through $Kq/2$) and fixed $\kappa>0$ small enough that $(2\kappa\log K)/c_D < \xi/2-(1-\rho)_+$ gives $\lambda_{\min,t}\ge K^{-1} T^{-C_6'\kappa}$ and $1-\lambda_{t,c}\le K T^{-c_6'\kappa}$ for some $c_6'>0$ and $C_6'>2\log K/c_D$ chosen with $C_6'\kappa < \xi/2-(1-\rho)_+$ to allow for rounding; the inductive bound $\Sigma_t=o(\sqrt{q})$ remains valid, Step~3 costs $O(q^{1/2}(\log T)^2+q^{\rho+1/2}\log T)=O(T^{\xi(\rho+1/2)}\log T)$, and Step~4 costs $O(T^{1-c_6'\kappa}+T^{1-\alpha})$, giving $-\log p_T(\mu)=O(T^{1-\eta})$ for $\eta=\frac12\min\{1-\xi(\rho+1/2),\,c_6'\kappa,\,\alpha\}>0$.
\end{proof}

\subsection{Tied suboptimal levels and uniform suffix concentration}\label{subsec:repeated-subopt}
\begin{proof}[Proof of Theorem~\ref{thm:adaptive-slower-zero}\textnormal{(2)}]
Assume $K\ge 3$, $B=\{a\in[K]:\mu_a=m\}$ has $\abs{B}\ge 2$ for some $m\in(0,\mu_i)$ (so $i\notin B$), and $\beta_t\ge c_\beta t^\rho$ for all $t\ge t_*$, with constants $c_\beta>0$ and $\rho>0$. Fix an arm $j\in B$. For $\delta\in(0,\frac12\min\{m,1-m\})$, define the perturbed parameter vector $\nu(\delta)\in(0,1)^K$ by
\begin{equation}\label{eq:nu-pert}
  \nu_a(\delta) \coloneqq
  \begin{cases}
    m + \delta & \text{if } a = j,\\
    m & \text{if } a \in B\setminus\{j\},\\
    m/2 & \text{if } \mu_a > m,\\
    \mu_a & \text{if } \mu_a < m.
  \end{cases}
\end{equation}
All coordinates of $\mu$ and $\nu(\delta)$ lie in a fixed compact subinterval $\mathcal{I}_0\subseteq(0,1)$ independent of $\delta$. Under $\nu(\delta)$, arm $j$ is the unique best arm, every $b\in B\setminus\{j\}$ (nonempty since $\abs{B}\ge 2$) has gap $\nu_j(\delta)-\nu_b(\delta)=\delta$, and every outside arm $a\notin B$ has gap $\nu_j(\delta)-\nu_a(\delta)\ge\Delta_{\mathrm{out}}>0$ bounded away from zero independently of $\delta$.

Set first $\delta=\delta_T\coloneqq 1/\log T$ and $\nu_T\coloneqq\nu(\delta_T)$, and define the suffix start $t_0\coloneqq\lceil T\delta_T^6\rceil$ and the \emph{horizon-uniform} tolerance $u\coloneqq\delta_T^6=(\log T)^{-6}$. (Using a horizon-uniform tolerance $u$ on $t\ge t_0$, rather than $C\log T/\beta_t$, avoids introducing a factor $\beta_t^K$ into $r^{-K}$ in~\eqref{eq:challenger-tail} when no upper bound on $\beta_t$ is assumed.) Under $\PP_{\nu_T}$, for large $T$:
\begin{enumerate}
  \item By the multiplicative Chernoff bound on forced exploration up to $t_0-1$, every arm satisfies $N_{a,t_0-1}\ge c_1 t_0^{1-\alpha}\asymp T^{1-\alpha}(\log T)^{-6(1-\alpha)}$ outside probability $K\exp(-c_2 T^{1-\alpha}(\log T)^{-6})\le T^{-4}$.
  \item Applying~\eqref{eq:det-prefix-dev} with tolerance $u=(\log T)^{-6}$ across all $a\in[K]$ and deterministic prefixes $\lceil c_1 t_0^{1-\alpha}\rceil\le n\le T$ controls $\max_{t_0\le t\le T+1}\norm{m^{t-1}-\nu_T}_\infty\le u$ outside probability $O(T^{-4})$, since $t_0^{1-\alpha} u^2$ and $t_0^{1-\alpha} u/b_T$ grow as positive powers of $T$ up to polylogarithmic factors.
  \item For every $t\in\{t_0,\dots,T\}$, $t\ge t_*$ and $\beta_t\ge c_\beta t_0^\rho$, while $r=\min\{1/2,u/(2\eps)\}=u/(2\eps)$ depends only on $T$ and $\eps$. Hence Lemma~\ref{lem:challenger-tail} gives, uniformly over $\mathcal{F}_{t-1}$ and independently of how fast $\beta_t$ grows,
  \[
    \PP_{\nu_T}\bigl(U_t > u \;\big|\; \mathcal{F}_{t-1}\bigr)
    \le 2(2\eps)^K (\log T)^{6K} \exp\Bigl(-\tfrac12 c_\beta T^\rho (\log T)^{-6(\rho+1)}\Bigr)
    \le T^{-4},
  \]
  so $\PP_{\nu_T}(\max_{t_0\le t\le T} U_t > u)\le T^{-3}$.
  \item By Azuma--Hoeffding and $T^{-1}\sum_{t=1}^T t^{-\alpha}=O(T^{-\alpha})=O(\delta_T^6)$, we have $\norm{N_T/T-\bar{\lambda}_T}_1\le 2 K u + O(\delta_T^6)$ outside probability $2K\exp(-2T u^2)\le T^{-4}$.
\end{enumerate}

On the intersection $\mathcal{G}_T$ of~(1)--(4) ($\PP_{\nu_T}(\mathcal{G}_T^c)=O(T^{-3})$), since $2u=2\delta_T^6<\delta_T$, the empirical leader satisfies $k_t=j$ for all $t_0\le t\le T$. Applying~\eqref{eq:regret} against an optimizer $w_T^*\in\arg\max_{w\in\Delta_K} J_j(w,\nu_T)$, bounding the initial $t_0-1$ rounds by $\eps t_0/T=O(\delta_T^6)$ and $2\eps D_T/T=O(T^{-1/2})=O(\delta_T^6)$, and using concavity and Lipschitz continuity from Corollary~\ref{cor:game-props}(1) exactly as in the proof of Theorem~\ref{thm:cond-limit}, we obtain on $\mathcal{G}_T$:
\begin{equation}\label{eq:quant-game}
  J_j(N_T/T,\nu_T) \ge \tau(\nu_T) - C_1\delta_T^6.
\end{equation}

Let $\Delta_B=\{w\in\Delta_K:\operatorname{supp}(w)\subseteq B\}$ and denote the $B$-restricted game optimum by
\[
  V_B \coloneqq \max_{w\in\Delta_B}\ \min_{b\in B\setminus\{j\}}\ \min_{0\le x\le y\le 1}
  \bigl\{w_j d(x,m+\delta_T) + w_b d(y,m)\bigr\}.
\]
For each design $w\in\Delta_B$, write $H_B(w)$ for the objective inside this maximum. Testing $x=y=m$ gives $H_B(w)\le w_j\kl(m,m+\delta_T)\le C_B w_j\delta_T^2$. Maximizing gives $V_B\le C_B\delta_T^2$. Taking $w$ uniform on $B$ and applying~\eqref{eq:pair-gap-lower} gives $V_B\ge\abs{B}^{-1}\cdot\frac12\delta_T^2=:c_B\delta_T^2$. Hence $c_B\delta_T^2\le V_B\le C_B\delta_T^2$, and every maximizer $w_B^*\in\Delta_B$ satisfies $c_B\delta_T^2\le V_B=H_B(w_B^*)\le C_B w_{B,j}^*\delta_T^2$, hence $w_{B,j}^*\ge c_B/C_B>0$. Assign weight $A\delta_T^2$ to each arm $a\notin B$ (total outside mass $v_A=(K-\abs{B})A\delta_T^2$) and $(1-v_A)w_B^*$ on $B$. By~\eqref{eq:pair-gap-lower}, every outside pair $(j,a)$ ($a\notin B$) has cost at least $A\delta_T^2\min\{\frac12\Delta_{\mathrm{out}}^2,\frac14\eps\Delta_{\mathrm{out}}\}$ for large $T$; fixing $A$ large enough that this exceeds $C_B\delta_T^2\ge V_B$ yields $\tau(\nu_T)\ge(1-v_A)V_B$. Conversely, any $w\in\Delta_K$ with outside mass $v(w)\coloneqq\sum_{a\notin B} w_a$ satisfies $J_j(w,\nu_T)\le(1-v(w))V_B$ upon restricting rivals to $B\setminus\{j\}$. Combining these two inequalities with~\eqref{eq:quant-game} on $\mathcal{G}_T$ gives $(v(N_T/T)-v_A)V_B\le C_1\delta_T^6$, and dividing by $V_B\ge c_B\delta_T^2$ shows $v(N_T/T)=O(\delta_T^2)$ on $\mathcal{G}_T$. Since $v(N_T/T)\le 1$ and $\PP_{\nu_T}(\mathcal{G}_T^c)=O(T^{-3})=O(\delta_T^2)$,
\begin{equation}\label{eq:outside-mass}
  \E_{\nu_T}\left[\sum_{a\notin B} \frac{N_{a,T}}{T}\right] = O(\delta_T^2).
\end{equation}
Moreover, on $\mathcal{G}_T$ we have $J_j(N_T/T,m^T)\ge J_j(N_T/T,\nu_T)-(e^\eps-1)u \ge \frac12 c_B\delta_T^2$ for large $T$, so Proposition~\ref{prop:pair} applied under $\nu_T$ gives $p_T(\nu_T)\coloneqq\PP_{\nu_T}(\hat{a}_T\ne j)\le (K-1)T^2 e^{\eps-\frac12 c_B T\delta_T^2}+\PP_{\nu_T}(\mathcal{G}_T^c)\to 0$.

Now compare the observed trajectory laws $P_{\nu_T}$ and $P_\mu$ at horizon $T$. Include the forest noises, algorithmic draws, actions and pulled rewards. Omit all unobserved reward cells. Because the Laplace forest law and all round and terminal randomization kernels are identical under $\nu_T$ and $\mu$, the sequential Kullback--Leibler chain rule gives $\KL(P_{\nu_T}\Vert P_\mu)=\sum_{a=1}^K \E_{\nu_T}[N_{a,T}]\kl(\nu_{T,a},\mu_a)$. Since $j\in B$ while $i\notin B$, the event $\{\hat{a}_T=j\}$ has probability $q_T=1-p_T(\nu_T)$ under $\nu_T$ and probability at most $p_T(\mu)$ under $\mu$. Binary data processing and $\kl(q,p)\ge -q\log p - \log 2$ yield
\[
  \bigl(1-p_T(\nu_T)\bigr)\bigl[-\log p_T(\mu)\bigr]
  \le T\sum_{a=1}^K \E_{\nu_T}\left[\frac{N_{a,T}}{T}\right]\kl(\nu_{T,a},\mu_a) + \log 2.
\]
On $B\setminus\{j\}$, $\nu_{T,a}=\mu_a=m$ contributes $0$; at $a=j$, $\kl(m+\delta_T,m)=O(\delta_T^2)$; and for $a\notin B$, $\kl(\nu_{T,a},\mu_a)$ is uniformly bounded on $\mathcal{I}_0$ while~\eqref{eq:outside-mass} bounds the total expected weight by $O(\delta_T^2)$. Since $p_T(\nu_T)\to 0$, we obtain $-\log p_T(\mu)=O(T\delta_T^2)=O(T/(\log T)^2)$, which already implies~\eqref{eq:slower-zero}. Finally, repeating the identical proof at $\delta_T=T^{-r}$ with fixed $r>0$ chosen small enough that $(1-6r)(1-\alpha)>12r$, $(1-6r)\rho>6r$, and $6r<\min\{\alpha,1/2\}$ preserves stretched-exponential decay in steps~(1)--(4) and $T\delta_T^2=T^{1-2r}\to\infty$, giving $-\log p_T(\mu)=O(T^{1-2r})$.
\end{proof}

\begin{remark}[Experimental instances and open slower-scale regimes]\label{rem:experiments}
In~\cite[Section~7 and Appendix~K]{ChenBianWuTan2026}, \textnormal{AO-Pri-BAI} is implemented with $\beta_t=2\sqrt{t+1}$ ($\rho=1/2$) and $\alpha=1/4$ on multi-arm instances containing repeated suboptimal means; Theorem~\ref{thm:adaptive-slower-zero}(2) implies $\lim_{T\to\infty}-(b_T/T)\log p_T(\mu)=0$ on every such tied-suboptimal instance. When all $K$ means in $\mu$ are pairwise distinct and $\beta_t\asymp t^\rho$ with $0<\rho\le 1/2$, or when $\beta_t\to\infty$ diverges more slowly than every positive power of $t$, we do not determine the behavior of $-(b_T/T)\log p_T(\mu)$ for adaptive \textnormal{AO-Pri-BAI}.
\end{remark}

\section{Fixed-design frequentist attainment and universal impossibility}\label{sec:static-universal}

We finish by contrasting the adaptive Laplace-tree policy with one-shot terminal privatization at a fixed schedule (Theorem~\ref{thm:single-release}) and proving that no single consistent private policy can attain $\tau(\mu)$ universally across instances (Theorem~\ref{thm:no-universal}).

\begin{definition}[Causal policies on local-pull reward tables, pure $\eps$-DP, and consistency]\label{def:dp-policy}
Fix $K\ge 2$. The rules and the distributions of their independent random seeds are fixed without access to the unknown instance. At horizon $T\ge 1$, a causal bandit policy $\pi_T$ interacts sequentially with a binary reward table $X=(X_{a,s})_{a\in[K],\,1\le s\le T}\in\{0,1\}^{K\times T}$, where round-$t$ arm selection $A_t\in[K]$ depends randomized-causally on $(A_1,X_{A_1,N_{A_1,1}},\dots,A_{t-1},X_{A_{t-1},N_{A_{t-1},t-1}})$ and terminal recommendation $\hat{a}_T\in[K]$ depends randomized-causally on the $T$-round history, producing the visible transcript $C_T=(A_1,\dots,A_T,\hat{a}_T)$. We say that $\pi_T$ is \emph{pure $\eps$-differentially private} if $\PP(C_T=c\mid X)\le e^\eps \PP(C_T=c\mid X')$ for every transcript $c$ and every pair of tables $X,X'\in\{0,1\}^{K\times T}$ differing in at most one entry $(a,s)$. A horizon-indexed sequence $(\pi_T)_{T\ge 1}$ is \emph{consistent} if $p_T(\nu)=\PP_\nu(\hat{a}_T\ne i(\nu))\to 0$ as $T\to\infty$ for every $\nu\in(0,1)^K$ possessing a unique best arm $i(\nu)$.
\end{definition}

\begin{lemma}[Private change-of-measure inequality~{\cite[Appendix~D]{ChenBianWuTan2026}}]\label{lem:transfer}
Fix $K\ge 2$, $\eps>0$, and $T\ge 1$, and let $\pi_T$ be a causal pure $\eps$-differentially private policy at horizon $T$. Let $\nu,\mu\in(0,1)^K$ have unique best arms $i(\nu)\ne i(\mu)$, write $v_T(\nu)\coloneqq\E_\nu[N_T/T]\in\Delta_K$, and suppose $p_T(\nu)<1$. Then $p_T(\mu)>0$ and
\begin{equation}\label{eq:transfer}
  \bigl(1 - p_T(\nu)\bigr)\left[-\frac{1}{T}\log p_T(\mu)\right]
  \le \sum_{a=1}^K v_{T,a}(\nu)\, d(\nu_a,\mu_a) + \frac{\log 2}{T}.
\end{equation}
\end{lemma}
\begin{proof}
Fix any intermediate vector $u=(u_1,\dots,u_K)\in(0,1)^K$. Construct coupled reward tables $(X,Y)$ by drawing independent standard uniform variables $U_{a,s}\sim\Unif(0,1)$ across all cells $(a,s)\in[K]\times[T]$ and setting $X_{a,s}=\mathbf{1}\{U_{a,s}<\nu_a\}$ and $Y_{a,s}=\mathbf{1}\{U_{a,s}<u_a\}$, so the cell pairs $(X_{a,s},Y_{a,s})$ are independent across cells with $\PP(X_{a,s}\ne Y_{a,s})=\abs{\nu_a-u_a}$ in each cell. For a transcript $c=(a_1,\dots,a_T,\hat{a})$, let $k_c(X)\coloneqq\PP(C_T=c\mid X)$; by causality $k_c(X)$ depends only on the $T$ cells $\mathcal{R}(c)$ read along $c$. Define the likelihood ratio on those read cells changing $\Ber(u_a)$ to $\Ber(\mu_a)$ by
\[
  L_c(Y) \coloneqq \prod_{(a,s)\in\mathcal{R}(c)}
  \left(\frac{\mu_a}{u_a}\right)^{Y_{a,s}}
  \left(\frac{1-\mu_a}{1-u_a}\right)^{1-Y_{a,s}} > 0.
\]
Then $\PP_\nu(C_T=c)=\E[k_c(X)]$ and $\PP_\mu(C_T=c)=\E[k_c(Y)L_c(Y)]$. By the log-sum inequality (convexity of $(x,y)\mapsto x\log(x/y)$ on $[0,\infty)\times(0,\infty)$, omitting transcripts with $\E[k_c(X)]=0$),
\[
  \KL\bigl(\PP_\nu(C_T=\cdot)\,\big\Vert\,\PP_\mu(C_T=\cdot)\bigr)
  \le \sum_{c}\E\left[k_c(X)\left(\log\frac{k_c(X)}{k_c(Y)} - \log L_c(Y)\right)\right].
\]
Replacing unread entries of $Y$ by those of $X$ leaves $k_c(Y)$ unchanged, and group privacy across the differing read cells gives $\log(k_c(X)/k_c(Y))\le\eps\sum_{(a,s)\in\mathcal{R}(c)}\mathbf{1}\{X_{a,s}\ne Y_{a,s}\}$. Summing over $c$ reconstructs the coupled sequential run driven by $X$, under which each next cell $(A_t,N_{A_t,t})$ is selected before observing its independent uniform $U_{A_t,N_{A_t,t}}$; hence its conditional expected disagreement is $\abs{\nu_{A_t}-u_{A_t}}$ and its conditional expected contribution to $-\log L_{C_T}(Y)$ is $\kl(u_{A_t},\mu_{A_t})$. Summing over $t=1,\dots,T$ and taking the infimum over $u\in(0,1)^K$ bounds the transcript KL divergence by $T\sum_{a=1}^K v_{T,a}(\nu)d(\nu_a,\mu_a)<\infty$.

Finally let $E=\{\hat{a}_T=i(\nu)\}$, $q=\PP_\nu(E)=1-p_T(\nu)>0$, and $p=\PP_\mu(E)\le p_T(\mu)$. Finiteness of the transcript KL divergence forces $p>0$. If $p=1$ then $p_T(\mu)=1$ and the claim is immediate. Otherwise binary data processing and the bound $\log 2$ on binary entropy give
\[
 q[-\log p_T(\mu)]-\log 2
 \le q[-\log p]-\log 2
 \le \kl(q,p)
 \le T\sum_{a=1}^K v_{T,a}(\nu)d(\nu_a,\mu_a).
\]
This proves~\eqref{eq:transfer}, including $q=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single-release}]
Write $n=n^{(T)}$. Because $n$ is deterministic, changing one cell of the reward table alters at most one arm sum $S_a(n_a)$ by at most $1$, so the sum vector $(S_1(n_1),\dots,S_K(n_K))$ has $\ell_1$-sensitivity $1$; adding independent $Y_a\sim\Lap(1/\eps)$ and post-processing into $\arg\max_a (S_a(n_a)+Y_a)/n_a$ (together with the deterministic action sequence) is pure $\eps$-differentially private.

Let $\mu\in(0,1)^K$ have unique best arm $i$, and take $T$ large enough that $n_a\ge 1$ for all $a\in[K]$ (since $n/T\to w\in\operatorname{int}(\Delta_K)$). Fix a rival $j\ne i$ and condition on the empirical frequencies $u_i=S_i(n_i)/n_i\in\{0,1/n_i,\dots,1\}$ and $u_j=S_j(n_j)/n_j\in\{0,1/n_j,\dots,1\}$. The type probability includes the binomial coefficient. With $k=n_a u_a$ and $0^0=1$,
\[
 \PP_\mu(S_a(n_a)=k)=
 \binom{n_a}{k}u_a^k(1-u_a)^{n_a-k}e^{-n_a\kl(u_a,\mu_a)}
 \le e^{-n_a\kl(u_a,\mu_a)},
\]
since the prefactor is a binomial point mass, including when $u_a\in\{0,1\}$. The two arms are independent. Put $x_a\coloneqq[(S_a(n_a)+Y_a)/n_a]_0^1\in[0,1]$ for $a\in\{i,j\}$. Because $u_a\in[0,1]$, nonexpansiveness of clipping gives $n_a\abs{x_a-u_a}\le\abs{Y_a}$, and by continuity of $u\mapsto\eps\abs{x_a-u}+\kl(u,\mu_a)$ on $[0,1]$ we have $\eps\abs{x_a-u_a}+\kl(u_a,\mu_a)\ge d(x_a,\mu_a)$. On the event $\{(S_i(n_i)+Y_i)/n_i \le (S_j(n_j)+Y_j)/n_j\}$, monotonicity of clipping gives $x_i\le x_j$, so
\begin{align*}
  \eps\bigl(\abs{Y_i}+\abs{Y_j}\bigr)
  &\ge n_i\eps\abs{x_i-u_i} + n_j\eps\abs{x_j-u_j}\\
  &\ge T J_i(n/T,\mu) - n_i\kl(u_i,\mu_i) - n_j\kl(u_j,\mu_j).
\end{align*}
Since $\eps\abs{Y_i}$ and $\eps\abs{Y_j}$ are independent standard exponential variables, their sum has tail $\PP(\eps(\abs{Y_i}+\abs{Y_j})\ge s)=(1+s)e^{-s}$ for $s\ge 0$ (and probability $\le 1\le e^{-s}$ for $s<0$). Noting that $T J_i(n/T,\mu)\le\eps T$, multiplying by the joint frequency probability over the $(n_i+1)(n_j+1)\le(T+1)^2$ pairs $(u_i,u_j)$, and summing over all $K-1$ rivals gives
\[
  p_T(\mu) \le (K-1)(T+1)^2(1+\eps T)\exp\bigl(-T J_i(n/T,\mu)\bigr).
\]
Since $J_i(n/T,\mu)\to J_i(w,\mu)>0$ by Corollary~\ref{cor:game-props}, this proves consistency and $\liminf_{T\to\infty}-T^{-1}\log p_T(\mu)\ge J_i(w,\mu)$.

Conversely, let $(\pi_T)_{T\ge 1}$ be any consistent pure $\eps$-differentially private policy with $v_T(\nu)=\E_\nu[N_T/T]\to w$ for every unique-best $\nu\in(0,1)^K$. For every unique-best alternative $\nu\in\Alt_i$ (meaning $i(\nu)\ne i$), consistency gives $p_T(\nu)\to 0$, so taking $\limsup_{T\to\infty}$ in~\eqref{eq:transfer} yields $\limsup_{T\to\infty}-T^{-1}\log p_T(\mu)\le F(w,\mu,\nu)$ by continuity of $d$. Because unique-best instances in $\Alt_i$ are dense in $\Alt_i$, taking the infimum over such $\nu$ gives $\limsup_{T\to\infty}-T^{-1}\log p_T(\mu)\le J_i(w,\mu)$, proving~\eqref{eq:single-release-rate} and the converse. Since every maximizer of $J_i(\cdot,\mu)$ is interior (Corollary~\ref{cor:game-props}(3)), the final envelope assertion follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:no-universal}]
In either part, the assumed lower bound is strictly positive on every unique-best instance by Corollary~\ref{cor:game-props}(2)--(3), ensuring consistency of the policy sequence $(\pi_T)_{T\ge 1}$.

\emph{Part~(1) ($K=2$).} Fix $p\in(0,1)$ and consider unique-best alternatives $\nu_\delta=(p,p+\delta)\in(0,1)^2$ for small $\delta>0$ (where $i(\nu_\delta)=2$). Given any subsequence of horizons $(T_m)_{m\ge 1}$, compact diagonalization across a countable sequence $\delta_r\downarrow 0$ extracts a further subsequence along which $v_{T_m}(\nu_{\delta_r})$ converges to some $(q_r,1-q_r)\in\Delta_2$ for every $r$, and passing to a subsequence of $(\delta_r)$ gives $(q_r,1-q_r)\to(q,1-q)\in\Delta_2$. Because $T_m\to\infty$ is taken \emph{before} $\delta_r\downarrow 0$, consistency at each fixed $\nu_{\delta_r}$ applies without assuming consistency at ties: for every $\mu=(\mu_1,\mu_2)\in(0,1)^2$ with $\mu_1>\mu_2$ ($i(\mu)=1\ne 2$), Lemma~\ref{lem:transfer} gives along the extracted horizon subsequence
\begin{equation}\label{eq:two-arm-transfer}
  \limsup_{m\to\infty} -\frac{1}{T_m}\log p_{T_m}(\mu)
  \le q\, d(p,\mu_1) + (1-q)\, d(p,\mu_2).
\end{equation}
Specialize~\eqref{eq:two-arm-transfer} to $\mu=(p+a h,p-b h)$ with fixed $a,b>0$ and $h\downarrow 0$. For sufficiently small $h$, every point in $[p-bh,p+ah]$ has logit within $\eps/2$ of every other, so Lemma~\ref{lem:cost}(1) gives $d(x,y)=\kl(x,y)=(x-y)^2/(2p(1-p))+O(h^3)$ uniformly on $[p-bh,p+ah]^2$. Minimizing $\frac12(z-(p+ah))^2+\frac12(z-(p-bh))^2$ at $z=p+(a-b)h/2$ gives $J_1((\frac12,\frac12),\mu)=(a+b)^2 h^2/(8p(1-p))+O(h^3)$. Combining the hypothesis $\liminf_{T\to\infty}-T^{-1}\log p_T(\mu)\ge J_1((\frac12,\frac12),\mu)$ with~\eqref{eq:two-arm-transfer}, multiplying by $2p(1-p)/h^2$, and sending $h\downarrow 0$ yields
\[
  \frac{(a+b)^2}{4} \le q a^2 + (1-q) b^2,
  \qquad \forall a,b>0.
\]
Testing $a=1+t$ and $b=1-t$ gives $1\le 1+2(2q-1)t+t^2$ for both signs of small $t$, forcing $q=1/2$. Now fix any $\mu=(\mu_1,\mu_2)$ with $\mu_1>\mu_2$ and start the extraction from a subsequence $(T_m)$ realizing $\limsup_{T\to\infty}-T^{-1}\log p_T(\mu)$. Then~\eqref{eq:two-arm-transfer} with $q=1/2$ holds for every $p\in(0,1)$, and taking the infimum over $p\in(0,1)$ gives $\limsup_{T\to\infty}-T^{-1}\log p_T(\mu)\le J_1((\frac12,\frac12),\mu)$ by Corollary~\ref{cor:game-props}(2). Interchanging arm labels covers $\mu_2>\mu_1$, proving~(1).

To deduce~(2) for $K=2$, it suffices by~(1) to exhibit a unique-best instance $\mu\in(0,1)^2$ where $\tau(\mu)>J_1((\frac12,\frac12),\mu)$. Put $A(t)\coloneqq\log(1+e^t)$, choose $t,s$ with $t+s<0$ and $0<2s<\eps$, and take $\mu_1=A'(t+s)>\mu_2=A'(t-s)$, so $\logit\mu_1-\logit\mu_2=2s<\eps$. For any $z\in[\mu_2,\mu_1]$, $\abs{\logit z-\logit\mu_a}\le 2s<\eps$, so $d(z,\mu_a)=\kl(z,\mu_a)$. Differentiating $z\mapsto w\kl(z,\mu_1)+(1-w)\kl(z,\mu_2)$ gives $w(\logit z-\logit\mu_1)+(1-w)(\logit z-\logit\mu_2)=0$, so the unique minimizer $z^*(w)\in[\mu_2,\mu_1]$ satisfies $\logit z^*(w)=w(t+s)+(1-w)(t-s)=t+(2w-1)s$, i.e., $z^*(w)=A'(t+(2w-1)s)$. Substituting $\kl(A'(u),A'(v))=A'(u)(u-v)-A(u)+A(v)$ gives the exact closed form
\[
  J_1\bigl((w,1-w),\mu\bigr)
  = w A(t+s) + (1-w) A(t-s) - A\bigl(t+(2w-1)s\bigr).
\]
Differentiating with respect to $w$ at $w=1/2$ gives $A(t+s)-A(t-s)-2s A'(t) = \int_{t-s}^{t+s}[A'(u)-A'(t)]\,du > 0$, because $A'''(u)=e^u(1-e^u)/(1+e^u)^3>0$ makes $A'$ strictly convex on $(-\infty,0)$ (where $t+s<0$). Hence $w=1/2$ is strictly suboptimal at $\mu$, proving~(2) for $K=2$.

\emph{Part~(2) ($K\ge 3$).} Suppose for contradiction that $(\pi_T)$ satisfies $\liminf_{T\to\infty}-T^{-1}\log p_T(\mu)\ge\tau(\mu)$ on every unique-best $\mu\in(0,1)^K$. Fix $0<r<p<p'<1$. Using unique-best alternatives $\nu_\delta=(p,p+\delta,r,\dots,r)$ ($i(\nu_\delta)=2$) as $\delta\downarrow 0$, diagonalize along a horizon subsequence and a sequence $\delta_m\downarrow 0$ to obtain a limiting expected-allocation vector $q\in\Delta_K$ such that for every unique-best $\mu$ with $i(\mu)\ne 2$,
\begin{equation}\label{eq:multi-transfer}
  \tau(\mu) \le \liminf_{T\to\infty} -\frac{1}{T}\log p_T(\mu)
  \le q_1 d(p,\mu_1) + q_2 d(p,\mu_2) + \sum_{a=3}^K q_a d(r,\mu_a).
\end{equation}
First test $\mu^{(h)}=(p+h,p-h,r,\dots,r)$ ($i(\mu^{(h)})=1$) as $h\downarrow 0$: the $a\ge 3$ terms vanish because $d(r,r)=0$, while for small $h$, $d(p,p\pm h)=\kl(p,p\pm h)=h^2/(2p(1-p))+O(h^3)$, giving $\tau(\mu^{(h)})\le (q_1+q_2)h^2/(2p(1-p))+O(h^3)$. On the other hand, allocating weight $h$ to each arm $a\ge 3$ and $(1-(K-2)h)/2$ to arms $1$ and $2$ yields pair cost $(1-o(1))h^2/(2p(1-p))$ on $(1,2)$ by the uniform Taylor expansion above. The exact equal-weight minimizer has logit $\tfrac12(\logit(p+h)+\logit(p-h))$ and equals $p+O(h^2)$. The same design has cost at least $c_0 h$ on every pair $(1,a)$ ($a\ge 3$) by~\eqref{eq:pair-gap-lower} since $p-r>0$; thus $\tau(\mu^{(h)})\ge (1-o(1))h^2/(2p(1-p))$. Dividing by $h^2/(2p(1-p))$ and sending $h\downarrow 0$ forces $q_1+q_2=1$, hence $q_3=\dots=q_K=0$. Now test $\mu^*=(p,p,p',r,\dots,r)$, which has unique best arm $i(\mu^*)=3\ne 2$: since $q_3=\dots=q_K=0$ and $\mu_1^*=\mu_2^*=p$, the upper bound $q_1 d(p,p)+q_2 d(p,p)+0$ vanishes, contradicting $\tau(\mu^*)>0$ (Corollary~\ref{cor:game-props}(3)).
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

\subsection{Deterministic finite controls}\label{subsec:controls}
A standalone standard-library Python~3.12.3 script (\texttt{verify\_h42.py}, executed with assertions enabled and zero external dependencies) exercises six deterministic finite control suites corresponding to the constructions above:
\begin{enumerate}
  \item \emph{Dyadic forest covers and power-of-two subtree resets} ($4{,}095$ covers across tree depths $0\le d\le 11$, $10{,}240$ forest-size inequalities $K(2^{h_T}-1)<4KT$, and $14{,}416$ dyadic reset checks): checks binary partitioning, $\abs{\mathcal{C}(n)}=\operatorname{popcount}(n)$, freshness of $I(n)=[n-2^{v_2(n)}+1,n]$ and failure of naive leaf replacement at even counts ($n=2,4,8$), the exact count $2q-m-2$ and total length $mq-(q-1)$ of pre-$q$ nodes for $q=2^m$, and exclusion of all nodes with $\max I<q$ from $\mathcal{C}(n)$ for every $n\ge q$.
  \item \emph{Divergence representations and moduli} ($1{,}152$ parameter-epsilon grid tuples): checks agreement of primal~\eqref{eq:d-def} and clipped dual~\eqref{eq:dual}, the sharp second-argument Lipschitz constant $e^\eps-1$ (including boundary slope at $x=1$, $y\downarrow 0$), the quadratic-linear lower bound~\eqref{eq:d-sandwich}, and argument-order asymmetry $d(x,y)\ne d(y,x)$.
  \item \emph{Two-coordinate terminal Gibbs integrals and endpoint clipping} ($351$ midpoint Riemann integrations with mesh slack across $T\in\{1,3,15,60\}$, including $n_i=0$ and reversed empirical leaders $m_i<m_j$, plus $1{,}536$ endpoint checks): tests Proposition~\ref{prop:pair} and the clipping bound $n d(0,1/(n+2)),\, n d(1,1-1/(n+2))\le\eps$ used in Theorem~\ref{thm:fresh-node}.
  \item \emph{Single-release convolutions, negative-logit uniform suboptimality, and slower-scale ceilings} ($48$ floating-point evaluations of the closed Binomial--Laplace convolution formula, negative-logit comparison at $(-0.6,-1.4)$ with $\eps=1$ giving $J_1((0.51,0.49),\mu)-J_1((0.5,0.5),\mu)\approx 1.2875\times 10^{-5}>0$, and $560$ exact rational four-arm simplex checks of Corollary~\ref{cor:adaptive-upper}).
  \item \emph{\textnormal{AdaHedge} infinite-rate equivalence, asymmetric round-one initialization, and loss recurrences} ($12$ boundary checks for the asymmetric $\mathcal{B}_1$ box across $K\in\{2,3,4,5\}$ avoiding the $K=2$ symmetry trap $d(0.2,0.5)=d(0.8,0.5)$, $1{,}197$ greedy minimum-weight \textnormal{AdaHedge} updates testing $\Delta L_t\le K+1$ on synthetic sequences, a comparison of $D_{400}$ with $\sqrt{400}$, a subsequent 200-step check of the gap increase against the divergence budget, and exponent-window tests on nine values of $\rho$).
  \item \emph{Horizon-uniform suffix concentration.} For $K=3$, $\eps=1$, $\log T=120$ and $t=T(\log T)^{-6}$ in a real-valued numerical test, the bound in~\eqref{eq:challenger-tail} exceeds one at $u_t=20\log T/\beta_t$ with $\beta_t=\exp(t^{1/4})$, while $u=(\log T)^{-6}$ gives a bound below $T^{-4}$ even using only $\beta_t\ge t^{1/2}$. Four evaluations of the \emph{equal-weight} two-arm payoff divided by $\delta^2$ at $m=0.4$ are within eight percent of $(8m(1-m))^{-1}$. These evaluations do not optimize the weights.
\end{enumerate}
These finite arithmetic and floating-point tests screen formulas and edge cases; they do not constitute formal proofs of the asymptotic theorems.

\subsection{Comparison with existing Lean~4 formalizations}\label{subsec:formal-scope}
Google DeepMind's \emph{Formal Papers 2026} project~\cite{GoogleDeepMind2026BAI} (\texttt{arxiv/2610.04600} at commit \texttt{f9d1bd914e884d4f\allowbreak 49573abc7aa3f2ba\allowbreak 82fec413}, reported in the upstream metadata as Lean~4.36.0 with standard axioms) formalizes \texttt{arXiv:2610.04600v1}~\cite{ChenBianWuTan2026}. In namespace \texttt{Papers.\allowbreak arxiv\_2610\_04600}, we inspected the following declarations without rebuilding the project.
\begin{itemize}
  \item The divergence and game quantities appear in \texttt{Defs.lean} and \texttt{Divergence.lean} as \texttt{bernoulliDiv}, \texttt{privDiv}, \texttt{empExponent}, \texttt{optExponent} and \texttt{optExponent\_\allowbreak pos}. The local second-argument bounds there differ from the sharp global modulus proved here.
  \item The cover and estimator in \texttt{LaplaceTree.lean} are \texttt{prefixNodes} and \texttt{privMeanEst}. The sampling laws are \texttt{challenger\allowbreak Gibbs\allowbreak Measure} and \texttt{final\allowbreak Gibbs\allowbreak Measure}. In \texttt{ForestMechanism.lean}, \texttt{forestRoundStep\allowbreak Kernel} uses the product kernel with smallest-index ties, and \texttt{forestFinal\allowbreak Kernel} uses updated counts and means. See \texttt{isEpsDP\_\allowbreak aoPriPolicy} in \texttt{AoPriPolicy.lean} for transcript privacy.
  \item \texttt{neg\_log\_\allowbreak errorProb\_le} in \texttt{LowerBound.lean} uses the actual event probability $p<1$ in Lemma~\ref{lem:transfer} and keeps the binary entropy. The case $p=1$ is immediate here. In that module \texttt{lowerBound} assumes almost-sure allocation convergence under the product coupling, and \texttt{lowerBound\_\allowbreak of\_\allowbreak tendsto\_\allowbreak expectedAllocation} assumes convergence of expected allocations. Both require a common limit on the entire open cube and conclude an upper bound by the optimized value. Theorem~\ref{thm:single-release} uses only unique-best instances and gives the fixed-design value. The two-arm witness is \texttt{roundRobin\allowbreak LaplacePolicy} in \texttt{RoundRobin\allowbreak Policy.lean}.
  \item The theorem \texttt{upperBound} in \texttt{UpperBound.lean} gives the conditional almost-sure lower bound for $0<\alpha<1/2$.
\end{itemize}
We found no proofs in that project of Proposition~\ref{prop:pair}'s two-sided polynomial-factor terminal Gibbs bounds, Theorem~\ref{thm:fresh-node}'s fresh final-node lower bound and zero speed-$T$ unconditional exponent, Theorem~\ref{thm:cond-limit}'s conditional equality across $0<\alpha<1$ and unconditional rate window~\eqref{eq:rate-window}, Proposition~\ref{prop:det-slower} and Corollary~\ref{cor:adaptive-upper} on the $T/b_T$ scale, Theorem~\ref{thm:adaptive-slower-zero}'s vanishing slower-scale adaptive exponents, Theorem~\ref{thm:single-release}'s general-$K$ arbitrary-design frequentist attainment, or Theorem~\ref{thm:no-universal}'s private uniform admissibility and universal impossibility results.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}